\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{xcolor,microtype,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,urlcolor=blue!55!black,citecolor=blue!45!black,pdfauthor={Christopher D. Long},pdftitle={Exact nested inference for the scalar Behrens-Fisher problem}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\setlist{itemsep=3pt,topsep=5pt}
\title{Exact nested inference for the scalar Behrens--Fisher problem}
\author{Christopher D. Long\thanks{Submitting contributor. The manuscript text is primarily AI-generated.}}
\date{9 December 2026}
\begin{document}
\maketitle

\begin{abstract}
For two independent normal samples with unknown variances and
at least two observations each, we construct one nonrandomized p-value
from the sample mean difference and sample variances. Its null distribution
is uniform for every positive variance ratio. Inversion at all levels gives
nested central confidence intervals with positive finite half-widths.
One construction gives uniform exponential moments for standardized widths
and, as both sample sizes grow, attains the normal critical width in mean
square with the corresponding local power curve. Its exact p-value is a
computable $L^2$ limit with finite approximations whose probability of
error is controlled uniformly over Gaussian models.
At fixed sample sizes we identify sharp worst-case expected-length and
power bounds for homogeneous central intervals based on the sample variances.
When at least one group has three or more observations, a separate exact
nested family attains both bounds at every level and standardized departure.
With two observations per group, a single exact nested family can approach
both bounds with arbitrarily small relative loss uniformly over levels
and departures. Attainment of both bounds in this design remains open.
We also give a direct numerical bracket for a finite-sample optimal
family and a finite two-pair rule with an explicit uniform size error.
\end{abstract}

\section{A nested family and an exactly uniform nonrandomized p-value}
\label{sec:third-nested}

Let two independent normal samples have sizes $n_i\geq2$, means $\mu_i$,
and positive variances $\sigma_i^2$. Write
\[
 \nu_i=n_i-1,\quad \tau_i^2=\sigma_i^2/n_i,\quad
 D=\bar X_1-\bar X_2,\quad
 U=\nu_1S_1^2/n_1,\quad W=\nu_2S_2^2/n_2.
\]
For testing a proposed difference $\delta$, put
\[
 t=U/W,\qquad r=(D-\delta)^2/W,\qquad
 \theta=\tau_1^2/\tau_2^2,\qquad
 p=\nu_1/2,\ q=\nu_2/2,\ N=p+q+\tfrac12.
\]
Write $r_\delta$ for $r$ at the proposed difference $\delta$.
The null quotient distribution is the joint law of $(t,r_\delta)$
when $\delta=\mu_1-\mu_2$. Its nuisance parameter $\theta$ can take
any positive value. A single function of the two observed ratios gives
the following family of tests.
\begin{theorem}[A common exact p-value and nested central intervals]
\label{thm:third-nested}
Fix sample sizes $n_1,n_2\geq2$. Let $\varphi_{n_1,n_2}(t,r,b)$ be a
binary limit constructed in the proof, with $b\in(0,1)$ the test level.
On the full-measure set of $t$ specified in the proof, put
\[
 P_{n_1,n_2}(t,r)=
 \lim_{k\to\infty} k\int_r^{r+1/k}\int_0^1
       [1-\varphi_{n_1,n_2}(t,s,b)]\,db\,ds,\qquad r>0.
\]
On the remaining $t$, including $t=1$, put $P_{n_1,n_2}(t,r)=1/(1+r)$.
This jointly measurable function from $(0,\infty)^2$ to $(0,1)$ has
the following properties.
\begin{enumerate}
\item For each $t$, $r\mapsto P_{n_1,n_2}(t,r)$ is nonincreasing and right
continuous, with limits $1$ at zero and $0$ at infinity.
\item Under the null quotient distribution, the limiting statistic satisfies
\[
 \mathbb P_\theta\{P_{n_1,n_2}(t,r)\leq a\}=a
       \qquad\text{for every }\theta>0\text{ and }0<a<1.
\]
For the finite-stage approximations $P_j$, equation~\eqref{eq:third-finite-stage-calibration}
bounds the deviation from this uniform law.
\item The generalized inverse
\[
 g(t,a)=\inf\{r>0:P_{n_1,n_2}(t,r)\leq a\}
\]
is jointly measurable, positive, and finite. For every $t$ it is
nonincreasing and right continuous in $a$.
\end{enumerate}
For a proposed mean difference $\delta$, define $P_\delta=P_{n_1,n_2}(t,r_\delta)$,
with $P_{n_1,n_2}(t,0)=1$. At the true
difference this is an exactly uniform nonrandomized p-value. The intervals
\[
 I_a=[D-\sqrt{Wg(t,a)},\ D+\sqrt{Wg(t,a)}],\qquad 0<a<1,
\]
are a nested family with coverage exactly $1-a$ for every mean vector
and positive variance vector.
\end{theorem}

Below we write $P$ for $P_{n_1,n_2}$ when the sample sizes are fixed.

Kagan and Shalaevskii \cite{KaganShalaevskii1964} and, independently,
Linnik, Romanovskii and Sudakov \cite{LinnikRomanovskiiSudakov1964}
obtained nonrandomized similar regions at prescribed levels for
opposite-parity sample sizes. Linnik \cite[\S6, Theorems 6.3--6.4]{Linnik1967}
distinguished such regions from the measurable radial threshold in his
equation (6.6), which incorporates Wald's fourth axiom. Chambers
\cite[\S5]{Chambers} gives numerical approximations to ideal critical
curves at specified levels and sample sizes. A different class
of exact procedures uses residual directions as well as the sample
variances. The Bartlett--Scheff\'e Student construction gives an exact
pivot in that class \cite{Scheffe1943,Linnik1967}; Wang and Jia
\cite[\S3.1]{WangJia} give a matrix formulation. Even for equal sample
sizes the paired residual covariance is generally unavailable from the
two variances. Generalized p-values \cite{TsuiWeerahandi} address a
different calibration criterion. Here exactness means that the ordinary
repeated-sampling null law of one statistic is uniform at every positive
variance ratio. Theorem~\ref{thm:third-nested} constructs that statistic
using only the mean difference and the two sample variances, for both
parities and with nested central acceptance intervals at all levels.
Its proof begins with a randomized rejection probability
calibrated at every level. Perturbations preserving these constraints
produce a binary limit and hence a nonrandomized decision.

Section~\ref{sec:third-moments} controls the resulting lengths.
Section~\ref{sec:third-constructive} gives an iterative alternative
to the continuity-point proof and a bound on its error.
Sections~\ref{sec:third-efficiency} and~\ref{sec:fourth-effective}
give the normal-width refinement and the finite evaluation guarantee.

\subsection{The quotient density and an exact differential potential}
Under the null, $U,W,(D-\delta)^2$ are independent and have distributions
$\tau_1^2\chi^2_{\nu_1},\tau_2^2\chi^2_{\nu_2},
(\tau_1^2+\tau_2^2)\chi^2_1$. Integrating out $W$ gives the density
\begin{equation}
 f_\theta(t,r)=C_\theta b(t,r)K_\theta(t,r),\qquad
 b=t^{p-1}r^{-1/2},\qquad
 K_\theta=[\theta^2+(1+t+r)\theta+t]^{-N},
 \label{eq:nested-density}
\end{equation}
where
\[
 C_\theta=\frac{\Gamma(N)}{\Gamma(p)\Gamma(q)\Gamma(1/2)}
       \theta^{q+1/2}(1+\theta)^{p+q}.
\]
All these densities are strictly positive on $(0,\infty)^2$.
We remove the common null line $t=1$ and use
$J=(0,\infty)\setminus\{1\}$ and $\Omega=J\times(0,\infty)$.

Direct differentiation gives $\mathcal MK_\theta=0$, where
\[
 \mathcal M=t\partial_{tt}+(1-t+r)\partial_{tr}-r\partial_{rr}
                    +(N+1)(\partial_t-\partial_r).
\]
The formal adjoint with respect to $dt\,dr$ is
\[
 \mathcal M^*h=t h_{tt}+(1-t+r)h_{tr}-r h_{rr}
                    +(2-N)(h_t-h_r).
\]
For $Th=(\mathcal M^*h)/b$ and a compactly supported smooth $h$,
integration by parts therefore gives
\begin{equation}
 \int_\Omega (Th)f_\theta\,dt\,dr=0\qquad(\theta>0).
 \label{eq:nested-annihilator}
\end{equation}
The operator acts only on $t,r$, also when $h$ has an additional level
coordinate $a\in(0,1)$.

\subsection{A calibrated scale seed}

Let $\xi,\eta$ be independent first coordinates of uniform directions on
the spheres in $\mathbb R^{\nu_1},\mathbb R^{\nu_2}$, with a fair sign
in dimension one. Put $Q_t=(\sqrt t\,\xi-\eta)^2$ and
\[
 G(t,x)=\mathbb E[1-\exp(-x/Q_t)],\qquad x>0,
\]
where the integrand is defined as $1$ when $Q_t=0$.
For positive $x$, the exponential is flat at $Q_t=0$; differentiation
under the expectation shows that $G$ is smooth and $G_x>0$.
For $t\in J$, $\mathbb P(Q_t=0)=0$. The sole omitted exceptional case
is $\nu_1=\nu_2=1,t=1$. Thus $G(t,0+)=0$ and $G(t,\infty)=1$,
uniformly for $t$ in compact subsets of $J$, by Dini's theorem.

Let $Z_1,Z_2$ be independent standard normals. For $\lambda>0$ define
\[
 A(\lambda)=\mathbb E[1-\exp\{-Z_1^2/(\lambda Z_2^2)\}]
   =1-e^{1/\lambda}\operatorname{erfc}(1/\sqrt\lambda).
\]
The identity follows from the standard Cauchy density, since
\[
 \mathbb E e^{-s(Z_1/Z_2)^2}
 =\frac2\pi\int_0^\infty\frac{e^{-s x^2}}{1+x^2}\,dx
 =e^s\operatorname{erfc}(\sqrt s).
\]
The function $A$ is smooth, strictly decreasing from $1$ to $0$.
Let $\lambda(a)$ be its smooth inverse for $a\in(0,1)$, and set
\[
 z(a)=-\tfrac12\log\lambda(a),\qquad
 u_0(t,r,a)=G(t,r e^{2z(a)}).
\]
Then $z:(0,1)\to\mathbb R$ is a smooth increasing diffeomorphism and
\begin{equation}
 0<u_0<1,\qquad (u_0)_r>0,\qquad (u_0)_a>0.
 \label{eq:nested-seed-monotonicity}
\end{equation}
The $r$ endpoint limits are zero and one, uniformly when $(t,a)$ ranges
over a compact subset of $J\times(0,1)$.

To check calibration, choose one orthonormal residual contrast from each
sample, scaled by $1/\sqrt{n_i}$, and let $R$ be their difference.
Under the null, $R$ and $D-\delta$ are independent centered normals with
variance $\tau_1^2+\tau_2^2$. Given $U,W$, the conditional representation
of $R$ is $\sqrt W(\sqrt t\,\xi-\eta)$. Consequently
\begin{equation}
 \int_\Omega u_0(t,r,a)f_\theta(t,r)\,dt\,dr=a
       \qquad(\theta>0,\ 0<a<1).
 \label{eq:nested-seed-calibration}
\end{equation}

\subsection{A common tail bound and the compact space of subsolutions}

On $\Omega\times(0,1)$ use the probability measure
$d\rho=e^{-t-r}dt\,dr\,da$. For $0\leq u\leq1$, define
\begin{equation}
 \begin{split}
 \mathcal C(u)=\int_0^1\int_J e^{-t}\bigg[
 &\int_0^1u(t,r,a)\frac{(u_0)_r(t,r,a)}{u_0(t,r,a)}\,dr\\
 {}+{}&\int_1^\infty(1-u(t,r,a))
        \frac{(u_0)_r(t,r,a)}{1-u_0(t,r,a)}\,dr\bigg]dt\,da.
 \end{split}
 \label{eq:nested-tail-cost}
\end{equation}
This is a nonnegative extended functional and $\mathcal C(u_0)=1$:
for each $t,a$, cancellation reduces the sum of the two inner integrals
to $\int_0^\infty(u_0)_rdr=1$. The functional is weak-star lower
semicontinuous on $\{0\leq u\leq1\}\subset L^\infty(\rho)$, because
its compact truncations are continuous and increase to $\mathcal C$.

\subsection{Proof of the nested interval theorem}

\begin{proof}[Proof of Theorem~\ref{thm:third-nested}]
Let $\mathscr S$ consist of
\[
 u=u_0+Th,\quad h\in C_c^\infty(\Omega\times(0,1)),\quad
 0<u<1,\quad u_r>0,\quad u_a>0,\quad\mathcal C(u)<2.
\]
The operator $T$ differentiates only in $t,r$. The seed belongs to
$\mathscr S$. Every member satisfies \eqref{eq:nested-seed-calibration}
at every level, by \eqref{eq:nested-annihilator}.

Let $X$ be the weak-star closure of $\mathscr S$ in the unit ball of
$L^\infty(\rho)$. This is a nonempty compact metrizable space. Its
elements satisfy $0\leq u\leq1$, $\mathcal C(u)\leq2$, and
\begin{equation}
 \int_0^1\int_\Omega u(t,r,a)f_\theta(t,r)\zeta(a)\,dt\,dr\,da
       =\int_0^1 a\zeta(a)\,da
 \label{eq:nested-integrated-constraints}
\end{equation}
for every $\theta>0$ and every smooth compactly supported $\zeta$.
Each is a weak-star continuous constraint: its coefficient divided by
the density of $\rho$ lies in $L^1(\rho)$. There is no restriction on
the number of these closed constraints.

The inequalities $u_r\geq0$ and $u_a\geq0$ also pass to the closure
in the sense of distributions. For example, the weak-star closed
inequalities $\int u\partial_a\psi\leq0$ for nonnegative compactly
supported smooth $\psi$ imply the second assertion. By Fubini and a
countable dense collection of one-dimensional test functions, almost
every slice in each coordinate has a nondecreasing representative.

The inclusion $X\to L^2(\rho)$ is of Baire class one. Indeed, finite
conditional-expectation projections associated with successively finer
finite partitions are weak-star-to-strong continuous and converge in
$L^2$ at each point. One may use dyadic partitions in the probability
coordinates $e^{-t},e^{-r},a$. The standard Baire continuity argument
therefore gives a dense set of continuity points of this inclusion.
For completeness, for each $\varepsilon>0$, the closed sets on which
the approximating continuous maps are $\varepsilon$-Cauchy from a fixed
index cover $X$. Baire's theorem, applied inside any nonempty open set,
gives a smaller open set on which the limit has arbitrarily small
oscillation. Intersecting the resulting dense open sets as
$\varepsilon\downarrow0$ gives the continuity points. This is the same
general mechanism used in Baire-category differential inclusions;
see, for example, \cite{DeLellisSzekelyhidi2009}.

We next construct packets preserving both monotonicities. Fix
$u=u_0+Th\in\mathscr S$, a cutoff $0\leq\chi\leq1$ in $C_c^\infty(J)$,
and a nonzero $F\in C_c^\infty((0,1))$ with
$\|F'\|_\infty\leq1/8$. Also fix any compact level interval
$I\subset(0,1)$ on which the packet is to retain its full amplitude.

There is $m>0$ such that
\begin{equation}
 2xG_x(t,x)\geq m
 \quad\text{if }t\in\operatorname{supp}\chi
                 \text{ and }G(t,x)\in\operatorname{supp}F.
 \label{eq:nested-logscale-lower-bound}
\end{equation}
In fact, uniform endpoint limits of $G$ confine these $x$ to a compact
positive interval, and $G_x$ is continuous and positive there.

Choose a smooth level cutoff $0\leq\beta\leq1$, compactly supported in
$(0,1)$, equal to one on both $I$ and the projection of
$\operatorname{supp}h$ onto the level coordinate. Require its two
transition regions to lie outside this projection and
\begin{equation}
 \left|\frac{d\beta}{dz}\right|
       \leq\frac{m}{8\|F\|_\infty}.
 \label{eq:nested-level-cutoff}
\end{equation}
Such a cutoff exists: in the coordinate $z\in\mathbb R$ take a plateau
covering the specified compact sets, and attach sufficiently long smooth
ramps on its two sides. Their finite support in $z$ corresponds to a
compact subset of $(0,1)$ in the level coordinate.

Where $\beta'(a)\ne0$ we have $u=u_0$. There
$(u_0)_a=z'(a)\,2xG_x(t,x)$, with $x=r e^{2z(a)}$. Equations
\eqref{eq:nested-logscale-lower-bound}--\eqref{eq:nested-level-cutoff}
therefore imply
\[
 |\beta'(a)F(u_0)|\leq (u_0)_a/8
\]
where the left side is nonzero. This is the reason for placing the
cutoff transitions where the subsolution agrees exactly with the seed.

Set
\[
 \mathfrak a(t,r,a)=\chi(t)\beta(a)F(u(t,r,a)),\qquad
 h_k=-\frac{b\mathfrak a}{tk^2}\cos(kt),\qquad v_k=Th_k.
\]
These potentials have compact support in all three coordinates. The
supports in $t,a$ are already compact, and the value cutoff $F(u)$
confines $r$ to a compact positive interval by the uniform endpoint
limits of $u$. Direct differentiation gives, uniformly on a fixed
compact set,
\begin{align*}
 v_k&=\mathfrak a\cos(kt)+O(k^{-1}),\\
 (v_k)_r&=\chi\beta F'(u)u_r\cos(kt)+O(k^{-1}),\\
 (v_k)_a&=\chi\{\beta F'(u)u_a+\beta'F(u)\}\cos(kt)+O(k^{-1}).
\end{align*}
All remainders have that compact support. Neither differentiation in
$r$ nor differentiation in $a$ acts on the phase. The leading derivative
terms have absolute values at most $u_r/8$ and $u_a/4$, respectively.
On the compact support both strict derivatives have positive minima.
Thus sufficiently large $k$ preserves $u_r>0$ and $u_a>0$.
The unchanged $r$ endpoint limits then imply $0<u+v_k<1$.

The cost change tends to zero, since it is an integral of the compact
packet against fixed integrable coefficients. Hence sufficiently large
$k$ preserves $\mathcal C(u+v_k)<2$. Adding $h_k$ to the original
potential proves $u+v_k\in\mathscr S$. Moreover, the Riemann--Lebesgue
lemma and $\cos^2(kt)=(1+\cos(2kt))/2$ give
\begin{equation}
 v_k\stackrel{*}{\rightharpoonup}0,\qquad
 \|v_k\|_2^2\longrightarrow\tfrac12
       \int\chi^2\beta^2F(u)^2\,d\rho.
 \label{eq:nested-packet-limits}
\end{equation}

Choose a continuity point $\varphi\in X$ and a sequence
$u_j\in\mathscr S$ converging weak-star to it. Then $u_j\to\varphi$
strongly in $L^2(\rho)$. Suppose $\varphi$ is not binary. Choose
$F,\chi$ as above and one compact level interval $I$ such that
\[
 B:=\int_{a\in I}\chi^2F(\varphi)^2\,d\rho>0.
\]
Such choices follow by exhaustion of the fractional-value set and by
rescaling a smooth bump to satisfy the derivative bound.
For each $j$, choose its cutoff $\beta_j$ by the construction above.
Although these cutoffs can depend on $j$, they all equal one on $I$.
Since $F$ is Lipschitz,
\[
 \liminf_j\int\chi^2\beta_j^2F(u_j)^2\,d\rho\geq B.
\]
Choose each frequency separately so that the resulting perturbation
$v_j$ preserves membership in $\mathscr S$, has
$\|v_j\|_2^2\geq B/8$, and its integrals against the first $j$ members
of a dense sequence in $L^1(\rho)$ are less than $1/j$ in absolute value.
The fixed-$j$ limits \eqref{eq:nested-packet-limits} allow all these
requirements; no uniform derivative or cost margin is needed.
The perturbations are uniformly bounded since both $u_j$ and $u_j+v_j$
lie in $[0,1]$. The diagonal conditions give $v_j\to0$ weak-star.
Continuity at $\varphi$ would make both $u_j$ and $u_j+v_j$ converge
strongly to $\varphi$, contradicting the lower energy bound. Therefore
$\varphi$ is binary almost everywhere.

We now make the simultaneous versions explicit. Almost every section in
$a$ is nondecreasing and binary. Define
\[
 P_0(t,r)=\int_0^1(1-\varphi(t,r,a))\,da.
\]
This is jointly measurable and takes values in $[0,1]$. On those sections
it is the location of the single jump, so
\begin{equation}
 \varphi(t,r,a)=\mathbf1\{a>P_0(t,r)\}
 \quad\text{for almost every }(t,r,a).
 \label{eq:nested-binary-representation}
\end{equation}
For each fixed $\theta$, equation
\eqref{eq:nested-integrated-constraints} and Fubini's theorem imply
\[
 \mathbb P_\theta\{P_0(t,r)<a\}=a
       \quad\text{for almost every }a.
\]
A monotone distribution function equal to $a$ almost everywhere must
equal $a$ everywhere: squeeze any $a$ between sequences of levels from
the full-measure equality set. Right limits then also give
$\mathbb P_\theta(P_0\leq a)=a$. This reasoning works separately for
every $\theta$ for the same statistic $P_0$; no intersection of
uncountably many exceptional level sets is needed.

The distributional inequality $\varphi_r\geq0$ implies
$\partial_rP_0\leq0$. For almost every $t$, $P_0(t,\cdot)$ therefore
has a nonincreasing version. Choose its canonical right-continuous
version by
\[
 P(t,r)=\lim_{m\to\infty}m\int_r^{r+1/m}P_0(t,s)\,ds
\]
on these slices. This limit exists at every positive $r$ on each such
slice and gives its right limit. The construction is jointly measurable.
The exceptional set of $t$ can be taken measurable by using a countable
dense set of distributional test functions. Initially define
$P(t,r)=1/(1+r)$ there. The new statistic agrees with $P_0$ almost
everywhere in $(t,r)$, so it retains every calibration identity and
\eqref{eq:nested-binary-representation}.

The finite tail cost supplies endpoint limits on one common set of $t$.
For almost every $t$ its integral over $a,r$ is finite. If
$\lim_{r\downarrow0}P(t,r)=L<1$, then for every $a\in(L,1)$ the
indicator in \eqref{eq:nested-binary-representation} equals one for all
$r>0$. Its lower-tail cost at that level is
\[
 \int_0^1\frac{(u_0)_r(t,r,a)}{u_0(t,r,a)}\,dr=\infty.
\]
Tonelli's theorem then makes the cost infinite on that $t$ slice, a
contradiction. Similarly, a limit $L>0$ as $r\to\infty$ makes the
indicator zero for every $a\in(0,L)$, and its upper-tail cost
$\int_1^\infty (u_0)_r/(1-u_0)\,dr$ diverges. Hence the two limits
are one and zero for almost every $t$.

Uniform calibration for even one value, say $\theta=1$, implies that
the set where $P$ is zero or one has two-dimensional Lebesgue measure
zero, since $f_1$ is strictly positive. On a nonincreasing slice, an
endpoint value at a finite positive $r$ would give an interval of such
values of positive length. Fubini therefore excludes this possibility
for almost every $t$. Combine these exceptions with the preceding
ones, and define $P(t,r)=1/(1+r)$ on the resulting null set of $t$
and on $t=1$. We have obtained all stated shape and endpoint properties
for every $t,r$, with modifications on a common null set for every
model and every level.

For this version of $P$, define
$g(t,a)=\inf\{r>0:P(t,r)\leq a\}$. Its value is positive and finite
by the endpoint limits. It is jointly measurable: the infimum can be
taken over positive rational $r$, giving a countable construction.
It is nonincreasing in $a$. To see right continuity, let $a_j\downarrow a$.
If $g(t,a_j)$ increased to a limit smaller than $g(t,a)$, choose $r$
strictly between them. Then $P(t,r)>a$, so for large $j$ also
$P(t,r)>a_j$, contradicting $r>g(t,a_j)$.

Right continuity of $P$ in $r$ shows that
\[
 P(t,r)\leq a\quad\Longleftrightarrow\quad r\geq g(t,a).
\]
The graph $r=g(t,a)$ has two-dimensional Lebesgue measure zero for
each fixed $a$. Consequently either strict or weak threshold rejection
has exact probability $a$ under every null model. The set of proposed
differences with $P_\delta>a$ is the open central interval with radius
$\sqrt{Wg(t,a)}$; its closure is $I_a$. The boundary has probability
zero at the true difference, so $I_a$ has exact coverage $1-a$.
Monotonicity of $g$ proves nesting, and the same function serves all
levels. This completes the proof.
\end{proof}

\paragraph{Compatible additional costs.}
The proof remains valid if the strict subsolution class is further
restricted by finitely many strict budgets $\mathcal J_j(u)<B_j$, provided
the seed satisfies each budget, each $\mathcal J_j$ is weak-star lower
semicontinuous on $0\leq u\leq1$, and every fixed compact packet above
eventually preserves each strict budget as its frequency tends to
infinity. The compact space then retains the corresponding weak bounds,
and the same frequency selection meets all finitely many strict margins.
Section~\ref{sec:third-moments} verifies these conditions for a uniform
exponential-moment cost. Thus its conclusions can be imposed on the
same nested family, not on a separately chosen family.

\paragraph{Scope.}
At each fixed level, the intervals are central with positive finite
radius depending only on the sample variances. Conditional normal
probabilities therefore show that the inverted test has power strictly
greater than its level at every nonzero mean departure, and power tends
to one as the absolute departure tends to infinity with variances fixed.
The construction concerns measurable critical curves in the sense of
Wald's fourth axiom as formulated by Linnik \cite[\S6]{Linnik1967}. It asserts no
continuity or differentiability in $t$ and does not conflict with
nonexistence results imposing such additional boundary regularity.

\section{Uniform exponential moments and shrinking exact intervals}
\label{sec:third-moments}

The existence construction can retain quantitative control of interval
length. This section verifies one additional cost constraint that is
compatible with the nested purification in Section~\ref{sec:third-nested}.
The constants below depend on the confidence level, but not on the sample
sizes, means, or variance ratio.

Put
\[
 V=\tau_1^2+\tau_2^2
   =\frac{\sigma_1^2}{n_1}+\frac{\sigma_2^2}{n_2},\qquad
 \beta(a)=\sqrt{\lambda(a)/2},\quad 0<a<1,
\]
where the exponential seed uses the unique positive solution of
\begin{equation}\label{eq:third-beta-calibration}
 a=1-\exp\!\left(\frac{1}{2\beta(a)^2}\right)
       \operatorname{erfc}\!\left(\frac{1}{\sqrt2\,\beta(a)}\right).
\end{equation}
The function $\beta$ is strictly decreasing and positive. It depends on
$a$ alone.

\subsection{The randomized seed has an exponential width distribution}

Let $L$ be an auxiliary unit exponential variable, independent of the
normal residual contrasts. Conditional on $U,W$, the seed
\[
 u_0(t,r,a)
   =\mathbb E\left[1-
       \exp\left\{-\frac{r}{\lambda(a)Q_t}\right\}\right],
 \qquad Q_t=(\sqrt t\,\xi-\eta)^2,
\]
is the distribution function, in $r$, of
$\lambda(a)Q_t L$. Its associated randomized interval half-width is
\[
 H_a^0=\sqrt{\lambda(a)}\,|R|\sqrt L,
 \qquad R=\sqrt U\,\xi-\sqrt W\,\eta.
\]
Unconditionally, $R\sim N(0,V)$. For $x\geq0$ and $Z\sim N(0,1)$,
\[
 \Pr\{|Z|\sqrt L>x\}
 =\mathbb E\exp(-x^2/Z^2)
 =e^{-\sqrt2 x}.
\]
For completeness, the last integral can be evaluated without a transform
table. For $a,b>0$, set
$I(a,b)=\int_0^\infty\exp(-az^2-b/z^2)\,dz$.
Differentiation in $b$ and the substitution
$z=\sqrt{b/a}/y$ show
$\partial_b I=-\sqrt{a/b}\,I$; the boundary value
$I(a,0)=\sqrt\pi/(2\sqrt a)$ gives
$I(a,b)=\sqrt\pi\exp(-2\sqrt{ab})/(2\sqrt a)$.
Apply this with $a=1/2$, $b=x^2$.
Consequently
\begin{equation}\label{eq:third-seed-exp-law}
 \frac{H_a^0}{\sqrt V}
 \sim \operatorname{Exponential}(\text{mean }\beta(a)).
\end{equation}
In particular, for every variance ratio,
\begin{equation}\label{eq:third-seed-exp-cost}
 \mathbb E\left[
   \exp\left\{\frac{H_a^0}{2\beta(a)\sqrt V}\right\}-1
 \right]=1.
\end{equation}
These auxiliary variables define a smooth subsolution. They are not used
by the final nonrandomized procedure.

\subsection{A cost uniform over the nuisance parameter}

By scale invariance it suffices to define the cost with $V=1$.
For $\theta>0$, take independent
\[
 A\sim\chi^2_{\nu_1},\qquad B\sim\chi^2_{\nu_2},\qquad
 U_\theta=\frac{\theta}{1+\theta}A,
 \qquad W_\theta=\frac{1}{1+\theta}B.
\]
Thus $T_\theta=U_\theta/W_\theta=\theta A/B$.
For a measurable $0\leq u(t,r,a)\leq1$, define the nonnegative
extended functional
\begin{equation}\label{eq:third-J-cost}
 \mathcal J_{\theta,a}(u)=
 \mathbb E\int_0^\infty
 \frac{\sqrt{W_\theta}}{4\beta(a)\sqrt r}
 \exp\left\{\frac{\sqrt{W_\theta r}}{2\beta(a)}\right\}
 [1-u(T_\theta,r,a)]\,dr,
\end{equation}
and put
\begin{equation}\label{eq:third-uniform-cost}
 \mathcal G(u)=\sup_{\theta>0}
               \int_0^1\mathcal J_{\theta,a}(u)\,da.
\end{equation}
If $u(t,r,a)=\mathbf1\{r>g_a(t)\}$, Tonelli's theorem and the
fundamental theorem of calculus give
\begin{equation}\label{eq:third-cost-width}
 \mathcal J_{\theta,a}(u)=
 \mathbb E_\theta\left[
   \exp\left\{\frac{\sqrt{W_\theta g_a(T_\theta)}}{2\beta(a)}\right\}-1
 \right].
\end{equation}
The same identity holds for a randomized threshold having distribution
function $u(t,\cdot,a)$, by conditioning and Tonelli.
Equation~\eqref{eq:third-seed-exp-cost} yields
\[
                         \mathcal G(u_0)=1.
\]

The reference probability measure in the purification argument can be
taken as $d\rho=e^{-t-r}\,dt\,dr\,da$ on
$\Omega\times(0,1)$. Each integral in \eqref{eq:third-uniform-cost} is weak-star
lower semicontinuous on $0\leq u\leq1$: restrict its nonnegative kernel
to an increasing sequence of compact subsets, apply weak-star continuity
on each compact subset, and then take a supremum. A supremum over
$\theta$ preserves lower semicontinuity. Thus $\mathcal G\leq2$ is a
weak-star closed condition.

We next show that compact oscillations preserve the strict inequality
$\mathcal G<2$. This requires uniformity in $\theta$, which does not
follow from pointwise weak convergence alone.

\begin{lemma}[Compactness of the cost kernels]
\label{lem:third-cost-kernels}
For a fixed compact set $K\subset\Omega\times(0,1)$, the family of
Lebesgue-density kernels representing
$\int_0^1\mathcal J_{\theta,a}$ on $K$, with $\theta>0$, is relatively
compact in $L^1(K)$. As $\theta\downarrow0$ or $\theta\to\infty$,
these restricted kernels converge to zero in $L^1(K)$.
\end{lemma}
\begin{proof}
Choose compact intervals $[t_-,t_+]$, $[r_-,r_+]$, and $[a_-,a_+]$
containing the projections of $K$, with positive lower endpoints,
$a_+<1$, and $r_+<\infty$.
On this set $\beta(a)$ has a positive lower bound. The factor multiplying
$1-u$ in \eqref{eq:third-J-cost} is bounded above by
\[
                         C\sqrt{B}\,e^{C\sqrt B},
\]
because $W_\theta\leq B$. This dominating random variable has finite
second moment, uniformly in $\theta$.
Consequently the $L^1(K)$ norm of the restricted kernel is at most
\[
 C\,\mathbb E\left[
 \mathbf1\{\theta A/B\in[t_-,t_+]\}\sqrt B e^{C\sqrt B}\right]
 \leq C'
 \Pr\{\theta A/B\in[t_-,t_+]\}^{1/2}.
\]
Since $0<A/B<\infty$ almost surely, this probability tends to zero at
both parameter endpoints.

On each compact subinterval of $0<\theta<\infty$, the joint gamma
densities of $(U_\theta,W_\theta)$ depend continuously on $\theta$.
They and their products with the displayed weight are dominated by an
integrable function of the form
$C u^{p-1}w^{q-1}e^{-c(u+w)}\sqrt w e^{C\sqrt w}$.
The change of variables $t=u/w$ and dominated convergence therefore give
$L^1(K)$ continuity of the kernel in $\theta$.
Adding its zero limits at the two endpoints gives a continuous map from
the compactified interval $[0,\infty]$ into $L^1(K)$. Its image is
compact.
\end{proof}

If $v_k$ is a uniformly bounded sequence, supported in $K$ and tending
weak-star to zero, the compactness lemma and a finite $\varepsilon$-net
in $L^1(K)$ imply
\[
 \sup_{\theta>0}
 \left|\int_0^1\mathcal J_{\theta,a}(u+v_k)\,da
       -\int_0^1\mathcal J_{\theta,a}(u)\,da\right|
 \longrightarrow0.
\]
Here the difference is linear in $v_k$; it is finite because the
perturbation is compactly supported. It follows that
$\mathcal G(u+v_k)<2$ for all sufficiently large $k$ whenever
$\mathcal G(u)<2$.

Thus the strict subsolution class used in Section~\ref{sec:third-nested}
may additionally impose $\mathcal G(u)<2$. It still contains $u_0$,
the same oscillatory perturbations remain admissible for sufficiently
large frequencies, and its weak-star closure satisfies
$\mathcal G\leq2$. No uniform margin over an approximating sequence of
subsolutions is needed; each frequency is chosen separately.

\subsection{A nested family with all moments}

\begin{theorem}[Uniform exponential moments]
\label{thm:third-moments}
For every pair $n_1,n_2\geq2$, the exact nested family in
Theorem~\ref{thm:third-nested} can be chosen so that, simultaneously for
every $0<a<1$ and every pair of positive variances, its half-width $H_a$
satisfies
\begin{equation}\label{eq:third-exp-bound}
 \mathbb E\exp\left\{
   \frac{H_a}{2\beta(a/2)\sqrt V}\right\}
 \leq 1+\frac4a.
\end{equation}
In particular, with $c_a=2\beta(a/2)$ and $K_a=1+4/a$,
\begin{align}
 \Pr\{H_a>x\sqrt V\}&\leq K_a e^{-x/c_a}
 &&(x\geq0),\label{eq:third-width-tail}\\
 \mathbb E H_a&\leq c_a\log K_a\,\sqrt V,
 \label{eq:third-mean-width}\\
 \mathbb E H_a^s&\leq K_a\Gamma(s+1)c_a^s V^{s/2}
 &&(s>0).\label{eq:third-width-moments}
\end{align}
All constants are independent of $n_1,n_2$, the means, and the variance
ratio.
\end{theorem}
\begin{proof}
Carry out the nested purification with the additional cost condition
just verified. For each $\theta$, the resulting family obeys
\[
 \int_0^1
 \mathbb E_\theta\left[
  e^{H_b/(2\beta(b)\sqrt V)}-1\right]db\leq2.
\]
The identification of slices holds for almost every $b$, which is enough
for this integral. Use the nested representative furnished by
Theorem~\ref{thm:third-nested}; its half-width $H_a$ is nonincreasing in
$a$. Fix any $a\in(0,1)$. For $a/2\leq b\leq a$,
\[
 H_b\geq H_a,\qquad \beta(b)\leq\beta(a/2).
\]
It follows that
\[
 2\geq \frac a2
 \mathbb E_\theta\left[
 e^{H_a/(2\beta(a/2)\sqrt V)}-1\right],
\]
which proves \eqref{eq:third-exp-bound} at every level, with no
exceptional set of levels. Markov's inequality gives
\eqref{eq:third-width-tail}, Jensen's inequality gives
\eqref{eq:third-mean-width}, and integration of the tail bound gives
\eqref{eq:third-width-moments}.
\end{proof}

\begin{corollary}[Finite expected length and consistency]
\label{cor:third-consistency}
The exact interval has finite moments of every positive order for every
normal model. Its expected length satisfies
\[
 \mathbb E\operatorname{length}(I_a)
 \leq 4\beta(a/2)\log(1+4/a)
 \sqrt{\frac{\sigma_1^2}{n_1}+\frac{\sigma_2^2}{n_2}}.
\]
Choose one such family for each pair of sample sizes. If the variances
are fixed and $n_1,n_2\to\infty$, then at every fixed level the half-width
tends to zero in $L^s$ for every $s>0$. Both interval endpoints converge
to $\mu_1-\mu_2$ in every $L^s$. The corresponding tests are consistent
against every fixed nonzero mean departure.
\end{corollary}
\begin{proof}
The half-width conclusion follows immediately from
\eqref{eq:third-width-moments} because $V\to0$. The centered sample mean
difference is $N(0,V)$ and also tends to zero in every $L^s$.
For a fixed nonzero departure $d$,
\[
 \Pr\{|\bar X_1-\bar X_2-\delta_0|\leq H_a\}
 \leq
 \Pr\{|(\bar X_1-\bar X_2)-(\mu_1-\mu_2)|\geq |d|/2\}
 +\Pr\{H_a\geq |d|/2\}\longrightarrow0.
\]
The expected-length estimate is twice
\eqref{eq:third-mean-width}.
\end{proof}

These quantitative conclusions concern existence of an exact family.
They do not provide an evaluation algorithm for its critical functions,
and the displayed constants are not claimed to be optimal.
Section~\ref{sec:third-efficiency} changes the seed to attain the normal
critical width as well, with its own compatible exponential-moment bound.

\section{An iterative construction with a quantitative convergence bound}
\label{sec:third-constructive}

The continuity-point step in Section~\ref{sec:third-nested} can be
replaced by an explicit sequence of admissible oscillatory perturbations.
The sequence has a quantitative $L^2$ modulus. This is an iterative
mathematical characterization, not a claim that its cutoff and frequency
choices have been reduced to an efficient certified numerical algorithm.

Use the reference probability measure
\[
 d\mu=f_1(t,r)\,dt\,dr\,da
 \quad\text{on }\Omega\times(0,1),
\]
where $f_1$ is \eqref{eq:nested-density} at $\theta=1$.
This measure and the reference measure used earlier are equivalent.
They induce the same weak-star topology on bounded subsets of
$L^\infty$: multiplication by their Radon--Nikodym density converts
each $L^1$ test function for one measure into an $L^1$ test function
for the other. All preceding compact-packet and closed-cost arguments
therefore remain valid.

Every smooth exact subsolution $u$ satisfies
\[
 \int u\,d\mu=\int_0^1a\,da=\tfrac12.
\]
Define its defect by
\[
 I(u)=\int u(1-u)\,d\mu=\tfrac12-\|u\|_{L^2(\mu)}^2.
\]
For $0\leq u\leq1$, $0\leq I(u)\leq1/4$; zero defect is equivalent
to being an indicator almost everywhere.

\begin{lemma}[A packet with uniform defect gain]
\label{lem:third-defect-gain}
Let $u$ be any strict smooth subsolution in the nested construction,
including the additional strict exponential-moment budget if desired.
If $I=I(u)>0$, there are admissible compact packets $v_k$ such that
$v_k\to0$ weak-star and, for all sufficiently large frequencies,
\[
 \|v_k\|_{L^2(\mu)}^2\geq\frac{\kappa^2 I^2}{16},
 \qquad \kappa=\frac1{72}.
\]
Here admissibility includes both strict monotonicities and every strict
budget retained in the construction.
\end{lemma}
\begin{proof}
Fix once and for all a smooth nondecreasing function $\eta$ with
$0\leq\eta\leq1$, $\eta(s)=0$ for $s\leq1/2$, $\eta(s)=1$ for
$s\geq1$, and $\|\eta'\|_\infty\leq4$. Set $\delta=I/8$ and
\[
 F_\delta(s)=\kappa s(1-s)
       \eta(s/\delta)\eta((1-s)/\delta).
\]
This is a smooth function compactly supported in $(0,1)$ and equals
$\kappa s(1-s)$ on $[\delta,1-\delta]$. Its derivative has norm at
most $9\kappa=1/8$: the derivative of $s(1-s)$ contributes at most
$\kappa$, and each cutoff derivative contributes at most $4\kappa$,
since it is supported where $s(1-s)\leq\delta$.

Write $w=u(1-u)$. Choose $0\leq\chi\leq1$ in $C_c^\infty(J)$ and a
compact level interval $A\subset(0,1)$ so that
\[
 \int(1-\chi)w\,d\mu\leq I/8,\qquad
 \int_{a\notin A}w\,d\mu\leq I/8.
\]
Such choices follow by compact exhaustion. Choose the level cutoff
$\beta$ by the log-scale ramp construction in
Section~\ref{sec:third-nested}, equal to one on $A$ and on the level
projection of the current potential's support. Then
$\int(1-\beta)w\,d\mu\leq I/8$ as well.
Outside the value band $[\delta,1-\delta]$, $w\leq\delta$, so its
discarded integral is at most $I/8$. Therefore the packet amplitude
$\mathfrak a=\chi\beta F_\delta(u)$ satisfies
\[
 \int\mathfrak a\,d\mu\geq\kappa(I-3I/8)
       \geq\kappa I/2.
\]
Cauchy--Schwarz for the probability measure $\mu$ gives
$\int\mathfrak a^2d\mu\geq\kappa^2I^2/4$.

The potential $h_k=-b\mathfrak a\cos(kt)/(tk^2)$ has all the
admissibility properties already proved. Its energy tends to
$\tfrac12\int\mathfrak a^2d\mu$. For sufficiently large frequency it
is therefore at least $\tfrac14\int\mathfrak a^2d\mu$, proving the
claimed lower bound. Weak-star convergence permits any additional
finite collection of small-inner-product requirements to be imposed
at the same time.
\end{proof}

\begin{theorem}[A strongly convergent sequence of exact subsolutions]
\label{thm:third-iterative}
Starting at the calibrated seed $u_0$, one can choose strict smooth
subsolutions $u_j$ with all exact level constraints, both strict
monotonicities, and the retained strict cost budgets, such that they
converge strongly in $L^2(\mu)$ to a binary function $\varphi$.
Writing $I_j=I(u_j)$ and
$\gamma=\kappa^2/32=1/165888$, the choices can ensure
\begin{equation}
 I_j\leq\frac1{I_0^{-1}+\gamma j},\qquad
 \|\varphi-u_j\|_{L^2(\mu)}^2\leq I_j+2^{-j-1}.
 \label{eq:third-iterative-rate}
\end{equation}
In particular, $I_j\leq(4+\gamma j)^{-1}$, so the displayed error
bound also has a completely numerical modulus independent of the
unknown model parameters.
The resulting binary limit yields the common p-value and nested family
of Theorem~\ref{thm:third-nested}, including the moment bounds when
that cost is retained.
\end{theorem}
\begin{proof}
If a zero-defect state is reached, it is already binary. Otherwise,
at step $j$ apply Lemma~\ref{lem:third-defect-gain} and select a
sufficiently large frequency so that $v_j=u_{j+1}-u_j$ is admissible,
has squared norm at least $\kappa^2 I_j^2/16$, and obeys
\begin{equation}
 |\langle u_i,v_j\rangle_{L^2(\mu)}|
 \leq\varepsilon_j:={\min}\{2^{-j-3},\ \kappa^2 I_j^2/64\}
       \qquad(0\leq i\leq j).
 \label{eq:third-prior-inner-products}
\end{equation}
There are only finitely many inner-product requirements at this step,
and weak-star decay of the packet satisfies all of them. Each strict
cost margin and derivative bound is also enforced by choosing the
frequency sufficiently large. No uniform margin across iterations is
assumed.

The exact null constraint preserves $\int u_jd\mu=1/2$. Thus
\[
 I_{j+1}=I_j-2\langle u_j,v_j\rangle-\|v_j\|_2^2
       \leq I_j-\gamma I_j^2.
\]
Taking reciprocals shows $I_{j+1}^{-1}\geq I_j^{-1}+\gamma$ whenever
the defect is positive, proving the first bound in
\eqref{eq:third-iterative-rate}. In particular, $I_j\to0$.

For $N>n$, the identity
\[
 \|u_N-u_n\|_2^2
 =\|u_N\|_2^2-\|u_n\|_2^2
       -2\sum_{j=n}^{N-1}\langle u_n,v_j\rangle
\]
and \eqref{eq:third-prior-inner-products} give
\[
 \|u_N-u_n\|_2^2
 \leq I_n-I_N+2\sum_{j=n}^{N-1}2^{-j-3}
 \leq I_n+2^{-n-1}.
\]
Therefore $u_j$ is strongly Cauchy in $L^2(\mu)$. Let $\varphi$ be
its limit. An almost everywhere convergent subsequence gives
$0\leq\varphi\leq1$, while strong convergence and $I_j\to0$ imply
$\int\varphi(1-\varphi)d\mu=0$. Hence $\varphi$ is binary.
Letting $N\to\infty$ proves the second error bound.

Uniform boundedness and strong $L^2$ convergence also imply weak-star
convergence: approximate an arbitrary $L^1$ test function by bounded
ones and use Cauchy--Schwarz on the latter. All integrated exact level
constraints, distributional monotonicities, and weakly closed cost
bounds therefore pass to $\varphi$. The common-version, all-level
calibration, and inverse-threshold arguments in
Section~\ref{sec:third-nested} now apply without any continuity-point
selection. This supplies the same conclusions by a strongly convergent
iterative construction.
\end{proof}

\subsection{A quantitative approximation to the p-value}

Define the finite-stage statistic
\[
 P_j(t,r)=\int_0^1[1-u_j(t,r,a)]\,da.
\]
It is nonincreasing in $r$. It need not be exactly uniform at a finite
stage. For the final common version $P$ and
$E_j=I_j+2^{-j-1}$, Jensen's inequality in the level coordinate gives
\begin{equation}
 \int_\Omega |P_j-P|^2f_1(t,r)\,dt\,dr\leq E_j.
 \label{eq:third-p-approximation}
\end{equation}
For any fixed variance ratio $\theta>0$, the density ratio is bounded:
\[
 \frac{f_\theta}{f_1}\leq B_\theta,
 \qquad
 B_\theta=\frac{C_\theta}{C_1}
 \left[\max\left\{
 \frac{2}{\theta(1+\theta)},\frac{2}{1+\theta},\frac1\theta
 \right\}\right]^N.
\]
Indeed this follows by comparing the positive coefficients in
$2+2t+r$ and $\theta(1+\theta)+(1+\theta)t+\theta r$.
Consequently the squared error under $f_\theta$ is at most
$B_\theta E_j$. Since $P$ is uniform, for every $\varepsilon>0$,
\[
 \sup_{0<a<1}|\mathbb P_\theta(P_j\leq a)-a|
       \leq\varepsilon+B_\theta E_j/\varepsilon^2.
\]
In particular,
\begin{equation}
 \sup_{0<a<1}|\mathbb P_\theta(P_j\leq a)-a|
       \leq\min\{1,\ 2(B_\theta E_j)^{1/3}\}.
 \label{eq:third-finite-stage-calibration}
\end{equation}
The constants are bounded uniformly when $\theta$ ranges over any fixed
compact subset of $(0,\infty)$. This last finite-stage bound is not
uniform over all positive variance ratios. The final limit nevertheless
has exact calibration for every ratio, as already proved.

\section{A nested family with asymptotically normal widths and power}
\label{sec:third-efficiency}

One stronger choice of the nested family retains all positive moments
and also approaches the normal critical width as both sample sizes
increase. Its moment constants are given below. The construction uses
the same differential potentials and simultaneous-level purification,
with a different smooth seed and one additional cost.

\subsection{A multi-contrast seed with vanishing auxiliary variation}

Put $m=\min(\nu_1,\nu_2)$, and let
\[
 J_m=|1+m^{-1}Z_*|,\qquad
 S_m=\sqrt{\chi_m^2/m},\qquad Z_*\sim N(0,1),
\]
with the displayed auxiliary variables independent. Let $c_m(a)$ be
the unique positive solution of
\begin{equation}
 \Pr\{|T_m|>c_m(a)J_m\}=a,\qquad 0<a<1,
 \label{eq:efficient-calibration}
\end{equation}
where $T_m$ has the Student distribution with $m$ degrees of freedom
and is independent of $J_m$. The tail in its critical value is smooth
and strictly decreasing from one to zero. Hence $c_m$ is smooth,
strictly decreasing, tends to infinity at $a=0$, and tends to zero at
$a=1$.

Let $\Xi_i$ be independent uniform directions on the spheres in
$\mathbb R^{\nu_i}$ and let $\Pi_m$ denote projection onto the first
$m$ coordinates. Define
\[
 Q_{m,t}=\frac1m\|\sqrt t\,\Pi_m\Xi_1-\Pi_m\Xi_2\|^2,
\]
and the smooth randomized seed
\begin{equation}
 u_{0,m}(t,r,a)=
 \mathbb E\,F_{J_m}\!\left(\sqrt{\frac{r}{c_m(a)^2Q_{m,t}}}\right),
 \label{eq:efficient-seed}
\end{equation}
where the integrand is one if $Q_{m,t}=0$.
The Student pivot underlying this seed is the classical residual-contrast
construction \cite{Scheffe1943,WangJia}. For equal sample sizes Linnik
\cite[\S6, equations (6.9)--(6.11)]{Linnik1967} describes conditioning
the paired test on the variance summaries. Choose $m$ orthonormal
residual contrasts in each sample and subtract
the corresponding scaled contrasts. The resulting coordinates $R_j$
are independent $N(0,V)$, independent of the sample mean difference,
and conditionally on $U,W$ satisfy
\[
 \frac1m\sum_{j=1}^mR_j^2=WQ_{m,t}.
\]
Thus the seed has exact level $a$ at every variance ratio. Its randomized
half-width $H^0_{m,a}$ satisfies
\begin{equation}
 H^0_{m,a}/\sqrt V\ \stackrel d=\ c_m(a)J_mS_m.
 \label{eq:efficient-seed-width}
\end{equation}

The folded-normal density of $J_m$ is positive on $(0,\infty)$.
Its upper tail, composed with the argument in
\eqref{eq:efficient-seed}, is flat at $Q_{m,t}=0$ for positive $r$.
Consequently the seed is smooth and strictly increasing in $r$.
It has the form $G_m(t,r e^{2z_m(a)})$ with
$z_m(a)=-\log c_m(a)$, a smooth increasing diffeomorphism onto
$\mathbb R$. The same log-scale ramp argument therefore preserves
monotonicity in $a$. The $r$ endpoint limits are zero and one uniformly
on compact $(t,a)$ sets. The only possible atom $Q_{m,t}=0$ occurs
when both residual dimensions are one and $t=1$, the already removed
common null line. All hypotheses of the nested and iterative packet
constructions are therefore satisfied. In applying those constructions,
replace the seed in the common tail functional
\eqref{eq:nested-tail-cost} by $u_{0,m}$ as well: both occurrences of
$u_0$ and its $r$ derivative there are replaced by the new seed and its
derivative. The resulting functional $\mathcal C_m$ satisfies
$\mathcal C_m(u_{0,m})=1$, retains the same lower semicontinuity and
endpoint coercivity, and supplies the strict budget $\mathcal C_m<2$.

\subsection{A uniform quantile bound and integrated convergence}

For every $m\geq1$,
\begin{equation}
 c_m(a)\leq\frac8{a^2}\qquad(0<a<1).
 \label{eq:efficient-quantile-bound}
\end{equation}
Here is an elementary proof. The chi-square Chernoff bound gives, for
$0<s\leq1/2$,
\[
 \Pr(S_m<s)\leq[s e^{(1-s^2)/2}]^m\leq\sqrt e\,s<2s.
\]
For $s\geq1/2$ the bound $\Pr(S_m<s)\leq2s$ is trivial. Conditioning
on an independent standard normal therefore gives
$\Pr(|T_m|>x)\leq2\mathbb E|Z|/x\leq2/x$.
For $J=|1+\varepsilon Z_*|$ with $0<\varepsilon\leq1$, its density
on $0\leq y\leq1/2$ is bounded by
\[
 \frac1\varepsilon\left[
 \phi\!\left(\frac{y-1}{\varepsilon}\right)
 +\phi\!\left(\frac{y+1}{\varepsilon}\right)\right]
 \leq\frac4{\sqrt{2\pi e}}<1.
\]
Use $\delta=a/2$ and $c=8/a^2$. Then
$\Pr(|T_m|>cJ_m)\leq\Pr(J_m<\delta)+\Pr(|T_m|>c\delta)\leq a$,
proving \eqref{eq:efficient-quantile-bound}.

Write $z_a=\Phi^{-1}(1-a/2)$. Since $J_m\to1$ and $S_m\to1$ in
$L^2$, and $|T_m|/J_m$ converges in distribution to $|N(0,1)|$,
quantile convergence gives $c_m(a)\to z_a$ at every fixed level.
Also $J_mS_m\to1$ in $L^2$ and
$\mathbb E[(J_mS_m)^2]=1+m^{-2}\leq2$. Hence
\[
 \mathbb E[(c_m(a)J_mS_m-z_a)^2]\longrightarrow0.
\]
Define the integrated seed risk
\begin{equation}
 R_m=\int_0^1 a^4\mathbb E[(c_m(a)J_mS_m-z_a)^2]\,da.
 \label{eq:efficient-seed-risk}
\end{equation}
The integrand is bounded by $256+2a^4z_a^2$, an integrable function
independent of $m$, because $\int_0^1z_a^2da=1$.
Dominated convergence therefore proves $R_m\to0$.

\subsection{A compatible squared-width cost}

Normalize $V=1$ and let $p_\theta(t,w)$ be the joint density of
$(T_\theta,W_\theta)$ used in Section~\ref{sec:third-moments}.
For a bounded measurable function $u$ nondecreasing in $r$, its
distributional derivative $D_ru$ is a positive locally finite measure.
Define
\[
 k_\theta(t,r,a)=a^4\int_0^\infty
          (\sqrt{wr}-z_a)^2p_\theta(t,w)\,dw\geq0,
\]
and
\begin{equation}
 \mathcal R_\theta(u)=\int k_\theta\,d(D_ru),\qquad
 \mathcal R(u)=\sup_{\theta>0}\mathcal R_\theta(u).
 \label{eq:efficient-risk-cost}
\end{equation}
These are nonnegative extended functionals on the monotone class.
For a smooth $u$, the measure is $u_r\,dt\,dr\,da$. For a binary
threshold $u=\mathbf1\{r>g(t,a)\}$, it is
$dt\,da\,\delta_{g(t,a)}(dr)$, so
\begin{equation}
 \mathcal R_\theta(u)=\int_0^1a^4
       \mathbb E_\theta[(H_a/\sqrt V-z_a)^2]\,da.
 \label{eq:efficient-risk-width}
\end{equation}
For the seed, \eqref{eq:efficient-seed-width} gives
$\mathcal R(u_{0,m})=R_m$.

The functional $\mathcal R$ is weak-star lower semicontinuous on the
closed class of bounded functions nondecreasing in $r$. Indeed, for
every nonnegative smooth compact cutoff $\chi$ with $0\leq\chi\leq1$,
\[
 \int\chi k_\theta\,d(D_ru)
       =-\int u\,\partial_r(\chi k_\theta)\,dt\,dr\,da
\]
is weak-star continuous. The kernel $k_\theta$ is smooth on compact
subsets of the open domain, by the joint gamma density and its finite
moments. Taking a supremum over such cutoffs recovers
$\mathcal R_\theta$ by positivity, and taking a further supremum over
$\theta$ proves the assertion. This also explains why merely
integrating a signed derivative kernel without the positive Stieltjes
formulation would not establish lower semicontinuity.

For a smooth compact packet $v$, integration by parts gives the finite
difference
\[
 \mathcal R_\theta(u+v)-\mathcal R_\theta(u)
 =-\int v(t,r,a)\,a^4\int_0^\infty
       \left(w-\frac{z_a\sqrt w}{\sqrt r}\right)
       p_\theta(t,w)\,dw\,dt\,dr\,da.
\]
On any fixed compact support the signed kernel family in this formula
is relatively compact in $L^1$ as $\theta$ varies over $(0,\infty)$.
The proof is the same elementary compactness argument as in
Lemma~\ref{lem:third-cost-kernels}: on compact $a,r$ sets its magnitude
is dominated by $C(B+\sqrt B)$, where $W_\theta\leq B\sim\chi^2_{\nu_2}$;
Cauchy--Schwarz and the event $T_\theta\in[t_-,t_+]$ make its norm
vanish as $\theta\downarrow0$ or $\theta\to\infty$. On interior
parameter intervals, weighted gamma-density continuity gives $L^1$
continuity. A finite-net argument therefore makes the displayed cost
difference tend to zero uniformly in $\theta$ for every weak-star
vanishing compact packet.

Thus the strict additional budget
\begin{equation}
                 \mathcal R(u)<R_m+1/m
 \label{eq:efficient-risk-budget}
\end{equation}
contains the seed and is preserved by sufficiently high packet
frequencies. The weak-star closure retains the corresponding weak
inequality. The common tail cost in the nested construction supplies
the endpoint conditions; in particular no probability mass of the
final threshold is lost at zero or infinity when interpreting
\eqref{eq:efficient-risk-width}.

\subsection{Retaining uniform exponential moments}

This seed also has a uniform exponential bound. Independence and
$2J_mS_m\leq J_m^2+S_m^2$, together with
$J_m^2\leq2+2Z_*^2$, give
\begin{equation}
 \mathbb E e^{J_mS_m/8}
 \leq e^{1/8}(3/4)^{-1/2}(7/8)^{-1/2}<2.
 \label{eq:efficient-exp-seed}
\end{equation}
For the last factor use convexity:
$\mathbb E e^{S_m^2/16}\leq\mathbb E e^{Z^2/16}=(7/8)^{-1/2}$.
Replace the exponential cost denominator $2\beta(a)$ in
Section~\ref{sec:third-moments} by $8c_m(a)$. Its seed value is strictly
less than one by \eqref{eq:efficient-exp-seed}; its compact kernels
have precisely the same uniform $L^1$ compactness property.
The strict budget less than two is therefore compatible with
\eqref{eq:efficient-risk-budget} and the common tail cost.

The purified family can consequently be chosen to satisfy, at every
level and variance ratio,
\begin{equation}
 \mathbb E\exp\left\{\frac{H_a}{8c_m(a/2)\sqrt V}\right\}
       \leq1+4/a,
 \qquad
 \mathbb E\exp\left\{\frac{a^2H_a}{256\sqrt V}\right\}
       \leq1+4/a.
 \label{eq:efficient-exp-bound}
\end{equation}
The first bound follows by averaging the retained exponential cost
over levels $[a/2,a]$ and using nesting, exactly as before; the second
uses \eqref{eq:efficient-quantile-bound}.
These bounds give finite moments of every positive order and the same
uniform shrinking scale $\sqrt V$ as before, with constants independent
of the sample sizes and variance ratio.

\begin{theorem}[Normal critical width, uniformly over variance ratios]
\label{thm:third-efficiency}
For each sample-size pair choose the exact nested family by the preceding
construction, retaining the tail, exponential, and risk budgets. For
every fixed $a\in(0,1)$,
\begin{equation}
 \sup_{\theta>0}
 \mathbb E_\theta[(H_a/\sqrt V-z_a)^2]\longrightarrow0
       \quad\text{as }m=\min(n_1-1,n_2-1)\to\infty.
 \label{eq:efficient-pointwise-risk}
\end{equation}
The family also has all exact nested coverage properties and the
uniform exponential bound \eqref{eq:efficient-exp-bound}.
In particular, its expected length divided by $2\sqrt V$ tends to
$z_a$, uniformly over all positive variance ratios.
\end{theorem}
\begin{proof}
The retained risk budget gives, simultaneously for every $\theta$,
\[
 \int_0^1 b^4\mathbb E_\theta[(H_b/\sqrt V-z_b)^2]\,db
       \leq B_m:=R_m+1/m\longrightarrow0.
\]
This integral initially identifies the threshold slices almost
everywhere in $b$, which is sufficient for the displayed inequality.
Use the common nested representative from
Theorem~\ref{thm:third-nested}. Write $X_b=H_b/\sqrt V$ and fix
$0<\delta<\min(a,1-a)$.

For $b\in[a-\delta,a]$, $X_b\geq X_a$ and $z_b\geq z_a$, so
\[
 (X_a-z_a)_+\leq |X_b-z_b|+|z_b-z_a|.
\]
For $b\in[a,a+\delta]$, the reverse monotonicities give
\[
 (z_a-X_a)_+\leq |X_b-z_b|+|z_b-z_a|.
\]
Squaring, averaging over the corresponding interval, and using the
weighted risk bound proves
\begin{equation}
 \sup_{\theta>0}\mathbb E_\theta[(X_a-z_a)^2]
 \leq \frac{2B_m}{\delta}
       \{(a-\delta)^{-4}+a^{-4}\}
       +4\omega_a(\delta)^2,
 \label{eq:efficient-monotone-lift}
\end{equation}
where $\omega_a(\delta)=\sup_{|b-a|\leq\delta}|z_b-z_a|$.
First let $m\to\infty$ for fixed $\delta$, then let $\delta\downarrow0$.
Continuity of the normal quantile gives
\eqref{eq:efficient-pointwise-risk}, at every level with no exceptional
set of levels. The expected-length assertion follows from
Cauchy--Schwarz.
\end{proof}

\begin{corollary}[Uniform normal local power]
\label{cor:third-normal-power}
At level $a$, let $\pi_{n,\theta}(h)$ be the rejection probability when
the true mean difference departs from its null value by $h\sqrt V$.
For the same family,
\[
 \sup_{\theta>0}\sup_{h\in\mathbb R}
 \left|\pi_{n,\theta}(h)
       -\Pr\{|N(h,1)|>z_a\}\right|\longrightarrow0
       \qquad(m\to\infty).
\]
\end{corollary}
\begin{proof}
The width depends only on sample variances and is independent of the
mean difference. Conditional acceptance probability at normalized width
$x$ is
$A_h(x)=\Phi(x-h)-\Phi(-x-h)$, whose derivative in $x$ is at most
$2/\sqrt{2\pi}$ uniformly in $x\geq0$ and $h\in\mathbb R$.
Consequently the absolute power difference is at most
\[
 \frac2{\sqrt{2\pi}}
 \mathbb E_\theta|H_a/\sqrt V-z_a|
 \leq\frac2{\sqrt{2\pi}}
       \left\{\mathbb E_\theta[(H_a/\sqrt V-z_a)^2]\right\}^{1/2}.
\]
Apply \eqref{eq:efficient-pointwise-risk}.
\end{proof}

The three strict costs form a finite collection, so the quantitative
iteration in Section~\ref{sec:third-constructive} remains available:
at each step choose the frequency large enough for all strict margins.
Thus the normal-width refinement does not require abandoning the
strong convergence modulus. These statements are existence and
asymptotic assertions; they do not claim regularity of the critical
curve in the observed variance ratio or an efficient numerical
implementation of the iterative choices.

\subsection{Sharp finite-sample minimax expected length}
\label{sec:minimax-length}

Fix a level $0<a<1$ and both sample sizes. The loss is the expected
half-width in units of the true standard error $\sqrt V$, where
$V=\tau_1^2+\tau_2^2$. Write $s_i=S_i/\sqrt{n_i}$ and let
\[
 R(H)=\sup_{\tau_1,\tau_2>0}\mathbb E_{\tau_1,\tau_2}
       [H(s_1,s_2)/\sqrt V],\qquad
 b_m=\mathbb E\sqrt{\chi_m^2/m},\qquad q_m(a)=t_{m,1-a/2}.
\]
Here $H$ is measurable, nonnegative and homogeneous of degree one in
$(s_1,s_2)$. An interval is centered at $D$.

\begin{theorem}[Finite-sample minimax value]\label{thm:minimax-length}
Among all such half-widths giving coverage at least $1-a$ for every
positive variance pair, the minimum of $R(H)$ is $b_m q_m(a)$.
The same number is the infimum of $R(H_a)$ over the nonrandomized
exact nested families of Theorem~\ref{thm:third-nested}. For every
$\varepsilon>0$ a family can be chosen with
$R(H_a)< b_m q_m(a)+\varepsilon$ at the specified level.
\end{theorem}

\begin{proof}
Label the groups so $\nu_1=m$. Set $\tau_1=1$, $\tau_2=e^\eta$, and
write $X_i=s_i/\tau_i\sim\sqrt{\chi^2_{\nu_i}/\nu_i}$ independently.
With $L=\log(X_2/X_1)$ and $f(u)=H(1,e^u)$, the half-width is
$X_1 f(\eta+L)$. Suppose $M=R(H)<\infty$, and let $U_T$ be uniform
on $[-2T,-T]$, independently of the $X_i$. Given $X_1,X_2$, translating
this uniform law by $L$ changes it in total variation by
$d_T=\min(1,|L|/T)$. In particular, $d_T\to0$ almost surely.

Put $Y_T=f(U_T)$ and $F(x)=2\Phi(x)-1$ for $x\ge0$. The true
conditional coverage at $\eta$ is
$\mathbb E F(X_1 f(\eta+L)/\sqrt{1+e^{2\eta}})$.
Since the denominator is at least one, averaging over $\eta$ and
removing the shift gives $1-a\le\mathbb E F(X_1Y_T)+\mathbb E d_T$.
For each fixed $K>0$, applying the same argument to the truncated
width gives
\[
 b_m\mathbb E(Y_T\wedge K)
 \le M\sqrt{1+e^{-2T}}+K\mathbb E[X_1 d_T].
\]
Indeed the shifted truncated width is at most the original width,
and removing the shift costs at most $K X_1d_T$ conditionally.
Both error terms tend to zero by dominated convergence. The random
variable $Y_T$ is independent of $X_1$. Hence
$G(y)=\mathbb E F(X_1 y)=\Pr(|t_m|\le y)$ is increasing and concave on
$[0,\infty)$, since its density there is decreasing. Jensen's inequality
and $\Pr(Y_T>K)\le\mathbb E(Y_T\wedge K)/K$ give
\[
 1-a\le G\!\left(\mathbb E(Y_T\wedge K)\right)
           +\frac{\mathbb E(Y_T\wedge K)}{K}+\mathbb E d_T.
\]
First let $T\to\infty$ and then $K\to\infty$. This gives
$1-a\le G(M/b_m)$ and proves the lower bound. No limiting value of
$H(1,s)$ as $s\downarrow0$ was assumed.

For attainment in the uniformly valid class, take the $m$ residual
contrasts above and put $S=\sqrt{WQ_{m,t}}$. Then
$S/\sqrt V\sim\sqrt{\chi_m^2/m}$ independently of $D$. Consequently
$D\pm q_m(a)S$ covers exactly. The deterministic half-width
$q_m(a)\mathbb E[S\mid s_1,s_2]$ is homogeneous and has the same
expected width. Conditional Jensen applied to $F$ gives coverage at
least $1-a$. Its standardized expected half-width is $b_mq_m(a)$ at
every variance pair.

For the exact nested class, use the seed in \eqref{eq:efficient-seed}
with $J_\lambda=|1+\lambda Z_*|$, $\lambda>0$, in place of $J_m$.
Denote by $c_\lambda(b)$ the critical value determined by
$\Pr(|t_m|>c_\lambda(b) J_\lambda)=b$, with independent factors.
As $\lambda\downarrow0$, $c_\lambda(b)\to q_m(b)$ at each fixed
$b\in(0,1)$ by convergence in distribution and strict increase of the
limiting distribution function. Also $\mathbb E J_\lambda\to1$.
Choose $0<d<a$ small and then $\lambda$ small so that
$b_m c_\lambda(a-d)\mathbb E J_\lambda<B$, where
$B=b_m q_m(a)+\varepsilon/2$. The radial smoothness, endpoint limits,
and strict monotonicities used for \eqref{eq:efficient-seed} hold for
each fixed $\lambda>0$.

Normalize $V=1$ and add the strict budget $\mathcal L(u)<B$, where
\[
 \mathcal L(u)=\sup_{\theta>0}\frac1d\int_{a-d}^a
 \mathbb E\int_0^\infty
 \frac{\sqrt{W_\theta}}{2\sqrt r}
       [1-u(T_\theta,r,b)]\,dr\,db.
\]
The integral in $r$ gives the expected half-width at level $b$ by
the layer-cake formula. The seed meets the strict budget since its
mean half-width is $b_m c_\lambda(b)\mathbb E J_\lambda$, decreasing in
$b$. For each $\theta$ the integrated nonnegative kernel gives a
weak-star lower semicontinuous cost by compact truncation. On compact
packet supports the kernels are relatively compact in $L^1$ over
$\theta$: the argument in Lemma~\ref{lem:third-cost-kernels} applies
with weight bounded by $C\sqrt{W_\theta}\le C\sqrt B_0$, where
$B_0\sim\chi^2_{\nu_2}$ is the unscaled second residual sum of squares.
The fixed bounded level weight $\mathbf1_{[a-d,a]}/d$ preserves this
compactness. Thus sufficiently high packet frequencies preserve the
strict budget, and the compatible-cost argument in
Section~\ref{sec:third-nested} supplies an exact binary limit with
$\mathcal L\le B$. For its nested representative, $H_a\le H_b$
whenever $a-d<b<a$. Averaging over that interval gives $R(H_a)\le B$,
as required.
\end{proof}

\begin{corollary}[Simultaneous minimax attainment]
\label{cor:simultaneous-minimax-attainment}
If $\max(n_1,n_2)\ge3$, one nonrandomized exact nested family attains
$R(H_a)=b_mq_m(a)$ at every $a\in(0,1)$.
\end{corollary}

\begin{proof}
Use the unjittered residual-contrast seed: with $x=r/q_m(a)^2$, its
rejection probability is $u_*(t,r,a)=G(t,x)=\Pr(Q_{m,t}<x)$. Under
the null $\sqrt{WQ_{m,t}}/\sqrt V$ has law $S_m$ and is independent
of the normal numerator, so this seed has exact size and standardized
expected half-width $b_mq_m(a)$ at each ratio. Label the groups so
that $\nu_1=m$ and $\nu_2=M\ge m$. In equal dimensions $m=M\ge2$,
\[
 Q_{m,t}=(1+t-2\sqrt t\,Z)/m,
 \qquad Z=\Xi_1\cdot\Xi_2.
\]
By rotation invariance $Z$ has the first-coordinate sphere density
proportional to $(1-z^2)^{(m-3)/2}$ on $(-1,1)$. Put
$l(t)=(\sqrt t-1)^2/m$ and $v(t)=(\sqrt t+1)^2/m$.
The seed is continuous, equals zero for $x\le l(t)$, and equals one
for $x\ge v(t)$. On the open band $l(t)<x<v(t)$ it is smooth, with
$G_x>0$. In this case use $G_j=G$ on the open band in the argument
below, and put $L=G_x$ there.

If $M>m$, rotation invariance gives
$mQ_{m,t}\stackrel{d}=\|\sqrt t\,e_1-Y\|^2$, where $Y$ is the
projection of an $M$-dimensional uniform unit direction onto its first
$m$ coordinates. Its density on the open unit ball is
$f(y)=c(1-\|y\|^2)^{(M-m)/2-1}$, taken as zero elsewhere. This
follows by normalizing an $M$-vector of independent normals: the
squared projection radius has the beta law with shapes $m/2,(M-m)/2$,
independently of its uniform direction. Here the fractional band is
$l(t)<x<v(t)$ with $l(t)=(\max(\sqrt t-1,0))^2/m$ and the same
$v(t)$ as above.

Use smooth nonnegative cutoffs supported inside the unit ball and
increasing to one there, to obtain $f_j\uparrow f$. Let $G_j(t,x)$
be its integral on $B(\sqrt t\,e_1,\sqrt{mx})$. Moving this ball
to the unit ball in the integral shows that each $G_j$ is smooth
for $t,x>0$. Uniformly in $t,x$,
$0\le G-G_j\le\int(f-f_j)\to0$, so $G$ is continuous.
Writing $R=\sqrt{mx}$ and using surface measure $d\omega$ on the
unit sphere (counting measure for $m=1$) gives
\[
 (G_j)_x=\frac m2 R^{m-2}\int_{S^{m-1}}
                f_j(\sqrt t\,e_1+R\omega)\,d\omega
 \uparrow L(t,x).
\]
The limit is lower semicontinuous and strictly positive on the
fractional band: the moving sphere meets the open unit ball on a
nonempty relatively open set there. Polar integration gives
$G(t,x)=\int_0^x L(t,y)\,dy$ for every fixed $t$. Thus $G$ is
absolutely continuous in $x$ with derivative $L$ almost everywhere,
even when the surface integral at a tangency is infinite.

The sign of the potential controls expected width. Normalize $V=1$
and write $b(t,r)=t^{p-1}r^{-1/2}$ as in \eqref{eq:nested-density}.
At a fixed level, integration of $\sqrt W/(2\sqrt r)$ against the
joint density of $(t,W)$ gives the length kernel
\[
 d_\theta b(t,r)(t+\theta)^{-N},\qquad
 d_\theta=\frac{\Gamma(N)\theta^{q+1/2}}
                  {\sqrt{2(1+\theta)}\,\Gamma(p)\Gamma(q)}>0 .
\]
Its integral against $1-u$ is the expected half-width. For
$u=u_*+Th$, with a smooth compactly supported potential $h$, the
change in that width at the fixed level is therefore
\begin{align*}
 -d_\theta\int (t+\theta)^{-N}\mathcal M^*h\,dt\,dr
 &=-d_\theta\int h\,\mathcal M[(t+\theta)^{-N}]\,dt\,dr\\
 &=d_\theta N(N+1)\theta\int h(t+\theta)^{-N-2}\,dt\,dr .
\end{align*}
Indeed $\mathcal M$ acts on this function of $t$ alone by
$t\partial_{tt}+(N+1)\partial_t$. Thus every nonpositive potential
keeps the expected half-width at most $b_mq_m(a)$ at every ratio.

Take the weak-star closure of states $u_*+Th$ with $h\le0$ smooth
and compactly supported in the open band. Require $0<u<1$ and
$Lx_r+(Th)_r>0$, $Lx_a+(Th)_a>0$ there, where $x=r/q_m(a)^2$
and $x_r,x_a>0$. These lower semicontinuous expressions give the
slice derivatives almost everywhere. Absolute continuity on compact
slices and the unchanged plateaux give global monotonicity in $r,a$.
The notation $u_r,u_a$ below refers to these extended expressions.
For lower-endpoint control fix $s=m/2$, $V=1$, and impose one strict
inverse-moment budget at $\theta=1$:
\[
 \int_0^1 q_m(a)^s\,\mathbb E_1\int_0^\infty
    \tfrac{s}{2}W^{-s/2}r^{-1-s/2}u(U/W,r,a)\,dr\,da
          <2\mathbb E S_m^{-s}.
\]
Layer cake gives seed value $\mathbb E S_m^{-s}<\infty$. The
functional is lower semicontinuous by compact truncations; its
kernel is integrable on every packet support, since gamma integration
in $W$ at fixed $t$ has shape $p+q-s/2>0$. The zero potential thus
gives an admissible state.
The size constraints pass to this compact metrizable closure as in
\eqref{eq:nested-integrated-constraints}. For the binary-limit
argument choose the value bump $F$ nonnegative. For a fixed state put
$u_j(t,r,a)=G_j(t,x)+Th(t,r,a)$ and take
\[
 \mathfrak a_j=\chi(t)\beta(a)F(u_j),\qquad
 h_k=-\frac{b(t,r)\mathfrak a_j}{tk^2}\bigl(1+\cos(kt)\bigr)\le0 .
\]
Only the packet amplitude uses $G_j$; the underlying seed remains
$G$. Choose a closed value interval inside $(0,1)$ containing
$\operatorname{supp}F$ in its interior. On the support of $\chi$ the
corresponding seed-value band in $(t,x)$ is compact, by continuity
and the uniform limits of $G$ at zero and infinity. The positive
lower semicontinuous $2xL$ has a positive minimum there. With
$z(a)=-\log q_m(a)$ choose the slow level ramps as in
\eqref{eq:nested-level-cutoff}, off the level support of $h$. For
large $j$, uniform convergence ensures that $F(u_j)\ne0$ on a ramp
only inside the enlarged seed-value band. Hence
$|\beta' F(u_j)|\le u_a/8$ there.

After the cutoffs have been fixed, the supports of $\mathfrak a_j$
for all sufficiently large $j$ lie in one compact subset of the
open band: off the preceding potential support this follows from
uniform value approximation and the two endpoint limits. In equal
dimensions $F(G+Th)$ is smooth there and extends by zero across
the band edges. In unequal dimensions $u_j$ is smooth and its
$r,a$ derivatives increase pointwise to $u_r,u_a$ there. Compactness
and this monotonicity give, for all large $j$, uniform positive lower
bounds on both approximating derivatives on the compact set (cover
it by finitely many open sets of strict positivity). They are bounded
above by the respective extended derivatives. Thus the leading
$r,a$ derivatives of $Th_k$ satisfy the same bounds in terms of
$u_r/8,u_a/4$ as in the original packet proof. With $j$ held fixed
the additional nonoscillatory potential contributes $O(k^{-2})$ to
$Th_k$ and its $r,a$ derivatives. High frequencies preserve the state
inequalities and strict budget, and summing nonpositive potentials
preserves their sign. The weak-star and energy limits in
\eqref{eq:nested-packet-limits} hold with $F(u_j)$ in the amplitude.
Since $F(u_j)\to F(u)$ uniformly, $j$ may be chosen separately for
each state in the continuity-point argument to retain a fixed
positive energy whenever its limiting state is fractional. That
argument gives a binary limit $\varphi$.

Integrating $1-\varphi$ over the level and taking right limits in $r$
gives the same monotone representative $P$ and exact uniform law as
in Theorem~\ref{thm:third-nested}. The upper plateau, inherited almost
everywhere, gives $P(t,r)\le\Pr(|T_m|>\sqrt{r/v(t)})$ for all
$r>0$ on almost every $t$ slice, by right averaging. Hence its
limit at infinity is zero. If the limit at $r\downarrow0$ were less
than one on a positive-measure set of $t$, at each such $t$ a
positive interval of levels would have $\varphi=1$ almost everywhere
in $r$. The integral of $r^{-1-s/2}$ at zero diverges. Since the
$W$-integrated coefficient in the budget is positive at each $t$,
Tonelli would contradict the inherited finite budget. Finally,
uniformity under the positive density $f_1$ and slice monotonicity
exclude values zero or one at finite $r$ on almost every slice.
The common-null-set convention of Theorem~\ref{thm:third-nested}
now yields positive finite nested widths at every level.

Finally, for fixed $\theta$ and $0<d<a$, integrate the nonnegative
length cost over $(a-d,a)$. Compact truncation gives weak-star lower
semicontinuity, so its value at the binary limit is at most
$\int_{a-d}^a b_mq_m(b)\,db$. By nesting, $\mathbb E_\theta H_a$
is at most this bound divided by $d$. Sending $d\downarrow0$
and using continuity of $q_m$ gives the claimed upper bound for
every level and every positive ratio. The lower bound in
Theorem~\ref{thm:minimax-length} proves equality for the supremum.
\end{proof}

\subsection{Sharp finite-sample maximin power}
\label{sec:maximin-power}

For a test from a nested family $P$, let $\pi_P(a,\theta,h)$ denote
its rejection probability at level $a$ when the mean difference is
$\delta+h\sqrt V$. Let $T_m(h)=(Z+h)/X$, with independent
$Z\sim N(0,1)$ and $X\sim\sqrt{\chi^2_m/m}$. Define
\[
 B_{m,h}(a)=\Pr\{|T_m(h)|>q_m(a)\},\qquad m=\min(\nu_1,\nu_2).
\]

\begin{theorem}[Maximin power over variance ratios]\label{thm:maximin-power}
For $0<a<1$ and $h\ne0$, the nonrandomized exact nested families of
Theorem~\ref{thm:third-nested} satisfy
\[
       \sup_P\inf_{\theta>0}\pi_P(a,\theta,h)=B_{m,h}(a).
\]
If $\max(n_1,n_2)\ge3$, the same family as in
Corollary~\ref{cor:simultaneous-minimax-attainment} attains this
value simultaneously for every $a$ and $h$. For $n_1=n_2=2$ and
each prescribed $(a,h)$, the value can be approached arbitrarily closely.
\end{theorem}

\begin{proof}
\emph{Upper bound.}
Take any central test with measurable homogeneous half-width $H$
and size at most $a$ at every positive variance ratio. Label the groups so
$\nu_1=m$, set $\tau_1=1$, $\tau_2=e^\eta$, and use
$X_i=s_i/\tau_i$, $L=\log(X_2/X_1)$, $f(u)=H(1,e^u)$ as in
Theorem~\ref{thm:minimax-length}. Given $X_1,X_2$, rejection probability
is $\overline F_h(X_1 f(\eta+L)/\sqrt{1+e^{2\eta}})$, where
$\overline F_h(x)=\Pr(|Z+h|>x)$. For fixed $h$,
$\sup_{x>0}x|\overline F_h'(x)|<\infty$ by the Gaussian density. Replacing the
denominator $\sqrt{1+e^{2\eta}}$ by one changes rejection probability
uniformly in the cutoff by at most
$\tfrac12\log(1+e^{-2T})\sup_{x>0}x|\overline F_h'(x)|$ for $-2T\le\eta\le-T$.

Let $U_T$ be independently uniform on $[-2T,-T]$, and $Y_T=f(U_T)$.
Removing $L$ from the translated uniform variable costs at most
$\mathbb E\min(1,|L|/T)=o(1)$ in the averaged rejection probability.
Thus, writing $S_h(y)=\Pr(|T_m(h)|>y)$, the average power over this
range of $\eta$ equals $\mathbb E S_h(Y_T)+o(1)$. The same argument
at the null gives $\mathbb E S_0(Y_T)\le a+o(1)$.

The two-sided Student power function
$B_{m,h}(b)=S_h(S_0^{-1}(b))$ is increasing and concave on $[0,1]$,
with endpoint values given by continuity. To see this, condition on
$|Z|/X=y$ in the null model. The conditional law of
$X\sqrt{m+y^2}$ is $\chi_{m+1}$, by changing variables from $(|Z|,X)$
to $(y,X)$ in their joint density. The ratio of the folded noncentral
and central Student densities at $y$ is consequently
\[
 e^{-h^2/2}\,\mathbb E\cosh\!\left(
       h\,\frac{y}{\sqrt{m+y^2}}\chi_{m+1}\right).
\]
It increases in $y$, so $B_{m,h}'(b)$, this density ratio evaluated
at the decreasing cutoff $S_0^{-1}(b)$, decreases in $b$.
Jensen's inequality bounds the average alternative power by
$B_{m,h}(\mathbb E S_0(Y_T))+o(1)$. The infimum over variance ratios
cannot exceed this average. Sending $T\to\infty$ gives the upper bound.

\emph{Attainment with nonpositive potentials.}
Write $D_v=A+Bt+vr$, $A=\theta(1+\theta)$ and $B=1+\theta$, so
$K_\theta=D_\theta^{-N}$. With $f_{\theta,h}$ the quotient density
under the departure $h$, set $K_{\theta,h}=f_{\theta,h}/(C_\theta b(t,r))$.
Under $V=1$, conditional on $(t,r)$ in the central model,
$WD_\theta/\theta\sim\chi^2_{2N}$. Averaging the two signs of
the normal numerator and expanding the hyperbolic cosine gives
\[
 K_{\theta,h}
 =e^{-h^2/2}D_\theta^{-N}\sum_{j=0}^\infty
   \frac{(N)_j}{(1/2)_j\,j!}
   \left(\frac{h^2\theta r}{2D_\theta}\right)^j ,
\]
where $(v)_j$ is the rising factorial. The series and its first
two derivatives in $t,r$ converge locally uniformly, since
$D_\theta>0$ and the scalar power series has infinite radius.
Substitution in the operator of Section~\ref{sec:third-nested} gives
\[
 \mathcal M D_v^{-N}
 =N(N+1)(A+B)(v-\theta)D_v^{-N-2}.
\]
Differentiating $j\ge1$ times at $v=\theta$ gives
\[
 \mathcal M(r^jD_\theta^{-N-j})
 =-j(N+j)(A+B)r^{j-1}D_\theta^{-N-j-1}.
\]
The zeroth term is annihilated. All the other coefficients are positive
for $h\ne0$, so $\mathcal M K_{\theta,h}<0$ on the entire domain.
For every nonpositive compactly supported smooth potential $v_0$,
integration by parts therefore gives
\[
 \int (Tv_0)f_{\theta,h}\,dt\,dr
   =C_\theta\int v_0\mathcal M K_{\theta,h}\,dt\,dr\ \ge0 .
\]

For the unjittered seed in
Corollary~\ref{cor:simultaneous-minimax-attainment}, the residual
scale divided by $\sqrt V$ has law $X$, independently of $Z+h$.
Its rejection probability is thus $B_{m,h}(b)$ at every ratio and
level $b$. Every state used there has at least this power. For any
$0<d<a$, integrate the inequality in $b$ from $a-d$ to $a$.
At fixed $(\theta,h)$ the integrated power is weak-star continuous
because its density relative to $d\mu=f_1(t,r)\,dt\,dr\,db$ is in
$L^1(\mu)$. The binary limit inherits the inequality. Its nested
representative agrees with that limit almost everywhere in $(t,r,b)$.
By nesting, its power at $a$ is at least
$d^{-1}\int_{a-d}^a B_{m,h}(b)\,db$. Letting $d\downarrow0$ proves
the claim at every level. This argument applies to each $(\theta,h)$
for the very same binary limit.

\emph{Approximation at $(n_1,n_2)=(2,2)$.}
Fix $a,h$ and $\varepsilon>0$. Use the jittered seed $J_\lambda$
and $c_\lambda(b)$ from Theorem~\ref{thm:minimax-length}.
Its power $\Pr\{|T_m(h)|>c_\lambda(b)J_\lambda\}$ is independent
of $\theta$, increases in $b$, and tends to $B_{m,h}(b)$ at each
fixed $b$ as $\lambda\downarrow0$. Choose $0<d<a$ and then
$\lambda>0$ small enough that its power exceeds
$B_{m,h}(a)-\varepsilon$ throughout $[a-d,a]$. Add the strict cost
constraint
\[
 \sup_{\theta>0}\frac1d\int_{a-d}^a\int_\Omega
        (1-u) f_{\theta,h}\,dt\,dr\,db
        <1-B_{m,h}(a)+\varepsilon
\]
to the same purification. For fixed $\theta$ the integral is weak-star
continuous, so its supremum is lower semicontinuous. On every compact
packet support the kernels are relatively compact in $L^1$ over $\theta$.
Indeed $f_{\theta,h}/f_{\theta,0}$ is bounded uniformly in $\theta,t,r$
by the displayed series since $0<\theta r/D_\theta<1$. The central
density tends uniformly to zero on each compact subset of $\Omega$ as
$\theta\downarrow0$ or $\theta\to\infty$, and the noncentral density
is continuous in the interior parameters and data. The fixed bounded
level weight preserves this compactness. As in
Theorem~\ref{thm:minimax-length}, high frequencies preserve the strict
budget and the binary limit retains its weak inequality. Nesting then
gives $\pi_P(a,\theta,h)\ge B_{m,h}(a)-\varepsilon$ for every $\theta$.
\end{proof}

The supremum concerns worst-case power over the nuisance variance ratio
for a fixed standardized departure. Optimization at a prescribed interior
ratio, or with an arbitrary weighting of variance ratios, remains open.
We now examine simultaneous attainment for two observations per group.

\subsection{Joint approximation at every level with two observations per group}
\label{sec:two-uniform-approximation}

\begin{theorem}\label{thm:two-uniform-approximation}
Suppose $n_1=n_2=2$. For every $\varepsilon>0$, there exists one
nonrandomized exact nested family $P_\varepsilon$ such that, for all
$0<a<1$, $\theta>0$ and $h\in\mathbb R$,
\[
 \mathbb E_\theta[H_a/\sqrt V]\le e^{\varepsilon^2} b_1q_1(a),
 \qquad
 \pi_{P_\varepsilon}(a,\theta,h)
     \ge 2\Phi(-\varepsilon/2) B_{1,h}(a).
\]
Thus the sharp length and power values are jointly approachable with
relative errors tending to zero uniformly over all levels and departures.
\end{theorem}

\begin{proof}
Put $J=\exp(\varepsilon Z_*)$ with $Z_*$ an independent standard
normal. Let $c(a)$ be the positive solution of
$\Pr(|T_1|>c(a)J)=a$ for an independent standard Cauchy $T_1$.
The Cauchy distribution gives, with $q=q_1(a)=\cot(\pi a/2)$,
\[
 \mathbb E\arctan(c(a)J)=\arctan q,\qquad
 \mathbb E\arctan(1/(c(a)J))=\arctan(1/q).
\]
Strict increase and concavity of $\arctan$ on the positive axis yield
\[
           q/\mathbb E J\le c(a)\le q\mathbb E J^{-1}.
\]
Both expectations equal $e^{\varepsilon^2/2}$.

As in \eqref{eq:efficient-seed}, take the residual radius times $c(a)J$
as the randomized half-width. Divided by $\sqrt V$, it has the law of
$c(a)JX$ for $X\sim |N(0,1)|$ independent of $J$ and of the mean error.
The seed is exactly calibrated at each level and has standardized mean
half-width at most $e^{\varepsilon^2}b_1 q$.
For power, write $F(x)=\Pr(X\le x)$. Its density decreases on
$(0,\infty)$, so $F(x/k)\ge\min(1,1/k)F(x)$ for every $x,k>0$.
Conditional on $Z+h$ and $J$, the seed rejection probability is
$F(|Z+h|/(c(a)J))$. Comparing with $F(|Z+h|/q)$ and using
independence, its power is at least
\[
 B_{1,h}(a)\,\mathbb E\min(1,e^{-\varepsilon^2/2}/J)
       = 2\Phi(-\varepsilon/2) B_{1,h}(a).
\]
For the last equality split the normal integral at $Z_*=-\varepsilon/2$
and complete the square in the upper part.

It remains to preserve both bounds when removing the auxiliary
randomness. On $t\ne1$ the two possible residual scales in units of
$\sqrt W$ are $d_-(t)=|\sqrt t-1|$ and $d_+(t)=\sqrt t+1$.
Consequently the smooth seed rejection probability is
\[
 u_0(t,r,a)=\tfrac12\sum_{d\in\{d_-(t),d_+(t)\}}
     \Phi\!\left(\varepsilon^{-1}
             \log\frac{\sqrt r}{c(a)d}\right).
\]
The map $z(a)=-\log c(a)$ is a smooth increasing diffeomorphism
onto $\mathbb R$. Indeed $\arctan(e^v)$ has bounded derivatives of
every positive order and strictly positive first derivative. Its
expectation at $v=\log c+\varepsilon Z_*$ increases from zero to
$\pi/2$. The seed is strictly increasing in $r,a$ and has radial
limits zero and one uniformly on compact $(t,a)$ sets, since both
$d_\pm(t)$ and $c(a)$ are bounded above and away from zero there.
In the log-scale form $u_0=G(t,r e^{2z(a)})$, these limits and the
positive continuous derivative $G_x$ give
\eqref{eq:nested-logscale-lower-bound}. The common tail functional
\eqref{eq:nested-tail-cost} built from this seed again has value one
at the seed and bounds both radial tails in the limit.

Use the strict state class of Section~\ref{sec:third-nested}, with
nonpositive compactly supported potentials as in
Corollary~\ref{cor:simultaneous-minimax-attainment}. Its packets use
a nonnegative value cutoff and the factor $-(1+\cos(kt))$ in the
potential. The additional nonoscillating term and its contributions
to the radial and level derivatives are $O(k^{-2})$ on each fixed
packet support. The derivative margins, weak-star convergence,
limiting energy, and strict tail budget therefore give a binary limit
as in that corollary. For every smooth state, the signed length
identity of Corollary~\ref{cor:simultaneous-minimax-attainment} and the
signed power identity of Theorem~\ref{thm:maximin-power} give expected
length at most that of the seed and power at least that of the seed.
The null constraints are equalities throughout.

For each fixed $\theta,h$, integrate these bounds over $a-d<b<a$,
where $0<d<a$. The nonnegative length cost is weak-star lower
semicontinuous by compact truncation, and the integrated power is
weak-star continuous by integrability of its density. The same binary
limit therefore inherits both inequalities. For its nested
representative the width at $a$ is at most the average width on that
interval and the test decision at $a$ is at least the average
decision there. Let $d\downarrow0$ and use continuity of $q_1$ and
$B_{1,h}$ to obtain both displayed bounds at every level.
\end{proof}

\subsection{Necessary conditions for attainment with two observations per group}
\label{sec:two-two-rigidity}

Fix $0<a<1$ and put $q=q_1(a)$. Write $B(h)=B_{1,h}(a)$.
There is a distinction between the full observations and the summaries used
in Theorem~\ref{thm:third-nested}. With the full observations one may take
\[
 C=\{(X_{11}-X_{12})-(X_{21}-X_{22})\}/2.
\]
The interval $D\pm q|C|$ is deterministic and nested in $a$. Indeed,
$C/\sqrt V$ is standard normal independently of the mean difference,
so its expected length and power equal the two reference values at
every ratio. This is the signed residual construction underlying the
seed. Given only $s_1,s_2$, the magnitude $|C|$ is equally likely to be
$|s_1-s_2|$ or $s_1+s_2$. The restricted problem asks for a measurable half-width
depending on the two sample standard errors
alone; the following statements concern that class.

For a measurable nonnegative homogeneous half-width $H$ based on the
two sample standard errors, let $\pi_H(\theta,h)$ denote the power
of the associated central test. We first reduce the two objectives to
one. Since the standardized error is a normal location shift
independent of the standardized width, Tonelli's theorem gives
\[
 \int_{\mathbb R}\{1-\pi_H(\theta,h)\}\,dh
   =2\mathbb E_\theta[H/\sqrt V].
\]
Indeed, for any fixed width $y$ and noise value $z$, the set of shifts
$h$ satisfying $|z+h|\le y$ has length $2y$. The reference test has
standardized width $q|G|$, $G\sim N(0,1)$. Thus power at least $B(h)$
for every $h\ne0$ and every $\theta$ implies
$\mathbb E_\theta[H/\sqrt V]\le q\mathbb E|G|$ at every $\theta$.
For an exact interval this attains the minimax length by
Theorem~\ref{thm:minimax-length}.

\begin{proposition}[A prescribed level without the interval constraint]
\label{prop:two-two-fixed-test}
For each $0<a<1$ there is a nonrandomized test based only on $(t,r)$
with exact size $a$ at every variance ratio and power at least $B(h)$
at every ratio and departure. The rejection set in a fixed $t$ slice
is allowed to be an arbitrary measurable set of $r$.
\end{proposition}

\begin{proof}
Let $u_*$ be the equal mixture of the two signed-residual threshold
tests at this level, and let $O$ be the open band
$q^2(\sqrt t-1)^2<r<q^2(\sqrt t+1)^2$ in $\Omega$. The seed equals
$1/2$ on $O$ and is binary off it. Take the weak-star closure of the
states $u=u_*+Tk$ for $k\in C_c^\infty(O)$, $k\le0$, with
$0<u<1$ on $O$. They retain exact size by
\eqref{eq:nested-annihilator} and dominate the seed in power by the
signed integration-by-parts identity of Theorem~\ref{thm:maximin-power}.
Integration against each model density is weak-star continuous, so
these statements pass to the closure.

For clarity, the binary-limit argument takes place entirely inside
$O$. Choose a nonnegative smooth value cutoff $F$ supported inside
$(0,1)$ and a nonnegative smooth spatial cutoff $\chi$ supported
compactly in $O$. At a given state add the nonpositive potential
\[
 -\frac{b(t,r)\chi(t,r)F(u(t,r))}{t n^2}(1+\cos(nt)).
\]
Its image under $T$ is $\chi F(u)\cos(nt)+O(n^{-1})$ uniformly on
the compact support. Choose $F$ small enough that its amplitude leaves
positive room to both zero and one wherever it is nonzero.
For large $n$ the perturbed state remains admissible. These packets
converge weak-star to zero with limiting squared energy
$\tfrac12\int\chi^2 F(u)^2\,d\rho$, using the two-dimensional
reference measure $d\rho=e^{-t-r}dt\,dr$. The Baire continuity-point
argument of Section~\ref{sec:third-nested} now gives a binary state:
if its fractional set had positive measure, some fixed $\chi,F$
would give positive limiting energy along an approximating sequence
of states, contradicting strong $L^2$ continuity. The binary state
gives the asserted test. This construction imposes neither radial
monotonicity nor compatibility across confidence levels.
\end{proof}

\begin{proposition}[Strict upper bound on an attaining width]
\label{prop:two-two-cap}
If $\pi_H(\theta,h)\ge B(h)$ for all $\theta>0$, $h\ne0$, then
\[
            H(x,y)<q(x+y)
\]
for Lebesgue-almost every ratio $x/y>0$. In particular a deterministic
rule selecting one of $q|x-y|$ and $q(x+y)$ cannot be both exact
and maximin at all departures, even at this one level.
\end{proposition}

\begin{proof}
Normalize $\tau_1^2+\tau_2^2=1$. With $N_1,N_2,Z$ independent
standard normals, the observed standard errors are
$(\tau_1|N_1|,\tau_2|N_2|)$ and the mean error to be tested is $Z+h$.
The folded residual angle $\phi$ is uniform on $(0,\pi/2)$,
independent of its $\chi_2$ radius. If
$H(\tau_1\cos\phi,\tau_2\sin\phi)\ge c>q$ on a set of angles of
probability $d>0$, acceptance at $h>0$ is at least
\[
 d\{\Phi(-h/\sqrt{1+c^2})-\Phi(-h)\}.
\]
Here the radius dominates $|G|$, for $G$ an independent standard
normal, and $\Pr(0\le Z+h\le cG)$ is bounded below by the displayed
difference without $d$. The reference acceptance is at most
$2\Phi(-h/\sqrt{1+q^2})$ by taking the union of
$Z+h\le qG$ and $Z+h\le-qG$. Gaussian tail asymptotics contradict
domination as $h\to\infty$. Homogeneity therefore gives
$H(x,y)\le q\sqrt{x^2/\tau_1^2+y^2/\tau_2^2}$ at almost every
ratio. Take a countable dense set of variance allocations before
minimizing the bound over them. The minimum is $q(x+y)$.

Suppose equality holds on a set of ratios of positive measure. Pick
a Lebesgue density point $w$ and choose $\tau_1^2/\tau_2^2=w$.
On the whole Gaussian space set
$T=\tau_1N_1+\tau_2N_2$, $S=-\tau_2N_1+\tau_1N_2$.
These are independent standard normals, independent of $Z$.
Let $E_h=\{Z-qT\le-h\}$. Given $E_h$, $T\to+\infty$ in
probability: regressing $T$ on $Z-qT$ gives conditional mean
$-q(Z-qT)/(1+q^2)$ and an independent normal error of fixed variance.
Also $\Pr(Z+h<0\mid E_h)\le\Phi(-h)/\Pr(E_h)\to0$.

Given $T=u>0$ and $E_h$, $S$ remains standard normal. As $u\to\infty$,
$N_1,N_2$ are positive with probability tending to one, and the ratio
of the two observed scales in that quadrant equals
\[
 \frac{\tau_1(\tau_1-\tau_2 S/u)}
      {\tau_2(\tau_2+\tau_1 S/u)} .
\]
This is a smooth function of $S/u$ near zero with value $w$ and
nonzero derivative. Its preimage of the equality set has density one
at zero. Hence the probability of the equality set tends to one:
the density of $S/u$ is a Gaussian approximate identity. Explicitly,
on $|S|\le K$ the probability of its complement is at most
$u\|\phi_0\|_\infty$ times the measure of that complement in
$[-K/u,K/u]$, where $\phi_0$ is the standard normal density.
This tends to zero for fixed $K$, and then $K$ can tend to infinity.

On this part of $E_h$ the actual width is $qT$ and $0\le Z+h\le qT$.
Its contribution to acceptance from the positive quadrant alone is
at least $(1-o(1))\Pr(E_h)$. Each of the four quadrants contributes
the same acceptance probability after folding signs. Their sum exceeds the reference
bound $2\Pr(E_h)$ for large $h$, a contradiction. Thus equality is
confined to a null set of ratios.

A selector between the two stated endpoints would consequently choose
the smaller one almost surely under every model. The reference signed
residual width, conditional on the two observed magnitudes, chooses
each endpoint with probability one half. Conditional central normal
coverage strictly increases in the width, and the two endpoints differ
almost surely. The smaller endpoint therefore has coverage strictly
below the nominal value.
\end{proof}

\begin{proposition}[Stability at the variance-ratio endpoints]
\label{prop:two-two-boundary-stability}
Suppose the test is exact at level $a$ and has power at least $B(h_0)$
at every ratio for some fixed $h_0\ne0$. As $e\downarrow0$, both
$H(1,ev)$ and $H(ev,1)$ tend to $q$ in Lebesgue measure on every
compact subinterval of $0<v<\infty$.
\end{proposition}

\begin{proof}
Take any sequence $e_j\downarrow0$ and consider the rejection indicators
$u_j(d,x,y)=\mathbf1\{d>H(x,e_jy)\}$ on the positive octant.
Pass to a subsequential weak-star limit $u$ in $L^\infty$ against a
probability measure with strictly positive Lebesgue density. Take any
$s,b>0$ and set $(\tau_1,\tau_2)=(s,e_j b)$. Then the folded coordinates
$(d,x,y)$ have independent laws
$(\sqrt{s^2+e_j^2 b^2}|Z+h|,s|N_1|,b|N_2|)$ for independent standard
normals. Their densities converge in $L^1$ to those for
$(s|Z+h|,s|N_1|,b|N_2|)$. Thus $u$ has null rejection probability $a$
and alternative rejection probability at least $B(h_0)$ in the
limiting experiment, for all $s,b$.

Under its null, the polar angle of $(d,x)$ is uniform on the first
quadrant and independent of $(d^2+x^2,y^2)$. The latter coordinates
are independent scaled chi-squares with two and one degrees of
freedom, respectively. Their two-scale family is complete by uniqueness
of the bivariate Laplace transform. Thus conditional on almost every
radius and $y$, the angular rejection mass of $u$ is $a$. At fixed
$s,b$, the folded alternative likelihood ratio is
$e^{-h_0^2/2}\cosh(h_0d/s)$, strictly increasing in $d$. At each
radius the unique most powerful angular test of mass $a$ therefore
rejects at the largest $d$, precisely where $d>qx$. This test has
power $B(h_0)$. The lower bound on the power of $u$ forces equality
in the conditional comparison almost everywhere, so
$u=\mathbf1\{d>qx\}$ almost everywhere.

Every subsequential weak-star limit is this same binary function.
Consequently the rejection indicators converge in $L^1$ on compact
subsets of the positive octant: the absolute difference from a fixed
indicator is affine in an indicator. In the coordinates
$(d,x,y)=(xz,x,xv)$, homogeneity makes the new indicators
$\mathbf1\{z>H(1,e_jv)\}$. Integrate on $1\le x\le2$, $v$ in a
given compact interval and $q/2\le z\le 2q$. Convergence of these
indicators in $L^1$ forces convergence of $H(1,e_jv)$ to $q$ in
measure on the given interval. The argument applies to every sequence.
Interchanging the two samples gives the other limit.
\end{proof}

The same limiting experiment shows that $B(h_0)$ is sharp even among
exact fixed-level tests with arbitrary measurable rejection sets in
$(t,r)$. Indeed, for any such test $\psi(t,r)$ replace $u_j$ in the
proof by $\psi(x^2/(e_j^2y^2),d^2/(e_j^2y^2))$. The weak-star limit
still has conditional angular mass $a$, so its power at $h_0$ is at
most $B(h_0)$. It would inherit any larger lower bound uniform over
variance ratios. Thus Proposition~\ref{prop:two-two-fixed-test}
attains the maximin power at a prescribed level in this larger class.

\begin{proposition}[Constant risk and a common scale are impossible]
\label{prop:two-two-common-scale}
At a single nontrivial level an exact deterministic homogeneous width
cannot have constant finite standardized expected length over all
positive variance ratios. Moreover no exact all-level family with
finite expected length at each ratio at one level can have the form
$H_a(x,y)=c(a)S(x,y)$, even allowing arbitrary positive critical
values $c(a)$ and a measurable homogeneous scale $0<S<\infty$.
\end{proposition}

\begin{proof}
A nonnegative function $S$ with
$\mathbb E S(s_1,s_2)=k\sqrt V$ at every positive variance pair is
uniquely determined up to a null set:
\[
              S(x,y)=(k/b_1)\max(x,y),\qquad b_1=\sqrt{2/\pi}.
\]
In fact $\max(s_1,s_2)=\mathbb E[|C|\mid s_1,s_2]$ has mean
$b_1\sqrt V$. The difference of the proposed functions has zero
expectation and finite absolute expectation for every pair of scales.
Completeness of the independent scaled chi-square variables
$(s_1^2,s_2^2)$ follows by uniqueness of the two-dimensional Laplace
transform at all positive rates. This gives the identification.

For $d>0$ and positive population variances, strict conditional Jensen
for $u\mapsto 2\Phi(d u/\sqrt V)-1$ gives
\[
 \Pr\{|D-\delta|\le d\max(s_1,s_2)\}>
 \Pr\{|D-\delta|\le d|C|\}
 =\Pr\{|T_1|\le d\}
\]
under the null. As $\tau_2\downarrow0$ with $\tau_1$ fixed,
the left side tends to the right side by bounded convergence.
Thus every constant-risk candidate of positive finite mean has
nonconstant coverage. Zero mean gives zero coverage.

For the all-level assertion put $Y_\theta=S(s_1,s_2)/\sqrt V$.
Its mean is finite at each ratio by hypothesis. The coverage function
$L_\theta(c)=\mathbb E[2\Phi(cY_\theta)-1]$ is continuous and strictly
increasing from zero to one. At any one ratio $c(a)$ is therefore
the unique inverse quantile for coverage $1-a$ and ranges over all
positive values. Exactness at every ratio makes $L_\theta(c)$ common
to all $\theta$ for each $c>0$. The right derivative at zero is
$b_1\mathbb E Y_\theta$, by dominated convergence. This forces
constant standardized mean for $S$, contradicting the first assertion
at any fixed level.
\end{proof}

\begin{proposition}[The randomized benchmark is an extreme point]
\label{prop:two-two-extreme}
The two-sign seed $u_*$ at all levels is an extreme point of the
convex class of exactly calibrated rejection fields taking values in
$[0,1]$ and nondecreasing in both $r$ and $a$ (up to almost-everywhere
equality). In particular it cannot be expressed as a nontrivial
convex mixture of two exact nested central procedures.
\end{proposition}
\begin{proof}
Suppose $u_*=(u_1+u_2)/2$. The two fields agree with the seed on its
zero and one sets. For each fixed $t\ne1$ the open strip
\[
  q_1(a)^2(\sqrt t-1)^2<r<q_1(a)^2(\sqrt t+1)^2
\]
is connected in $(r,a)$ and the seed is constant there. For almost
every $t$, both summands must be constant on the strip up to null sets.
Indeed their distributional derivatives in each of $r,a$ are
nonnegative and sum to zero there. A locally integrable function
with zero gradient on a connected open set is constant there.
Consequently $u_1-u_*=c(t)\mathbf1_{\rm strip}$ almost everywhere
for a bounded measurable $c$ (take a weighted average on each strip).

For each fixed $\theta>0$, calibration makes the integral of this
difference against $f_\theta$ vanish at almost every level. In that
identity divide by $q_1(a)$ and set $r=q_1(a)^2s$. Take levels of
equality tending to one. The kernel is bounded by its value at $r=0$
after extracting the $r^{-1/2}$ factor in \eqref{eq:nested-density}.
Since the integral of $s^{-1/2}$ between the scaled endpoints is
$4\min(\sqrt t,1)$, the resulting majorant is integrable at zero and
infinity. Dominated convergence gives
\[
 \int_0^\infty
 \frac{c(t)t^{-1/2}\min(\sqrt t,1)}{(t+\theta)^{3/2}}\,dt=0
 \qquad(\theta>0).
\]
Write $(t+\theta)^{-3/2}$ as the Laplace transform of
$v^{1/2}e^{-tv}/\Gamma(3/2)$. Absolute integrability permits
interchange of integrals. Uniqueness of the Laplace transform first
in $\theta$ and then in $v$ forces $c=0$ almost everywhere. Thus
both summands are the seed.
\end{proof}

The approximation theorem also gives a concrete failure of strong
compactness. Take $\varepsilon_j\downarrow0$. The lognormal seeds
in Theorem~\ref{thm:two-uniform-approximation} converge to $u_*$
almost everywhere off the two band edges, since $c(a)\to q_1(a)$.
They converge in $L^1(\rho)$ by bounded convergence. For each $j$,
binary continuity points are weak-star dense in the corresponding
state closure. Choose one within weak-star distance $1/j$ of its seed,
using a common metric for the weak-star unit ball. These exactly
calibrated, jointly near-optimal decisions converge weak-star to $u_*$.
Every binary decision differs from $u_*$ by $1/2$ throughout the
fractional band up to null sets. Thus their $L^1(\rho)$ distance from
the limit is bounded below by half the positive measure of that band.
Together with Proposition~\ref{prop:two-two-extreme}, this explains
why neither this limiting argument nor a convex decomposition of the
benchmark supplies an attaining interval. The existence of a different
level-dependent deterministic width satisfying both sharp bounds
remains open.

\subsection{Power at a designated variance ratio or under a weighting}
\label{sec:interior-power}

Fix a level $a\in(0,1)$. Let $\Lambda$ be a probability measure on
$(\theta,h)\in(0,\infty)\times\mathbb R$ giving positive mass to
$h\ne0$. A point mass specifies one variance ratio and one departure.
Write $d=\nu_1+\nu_2$, $m=\min(\nu_1,\nu_2)$, and let $S_\Lambda$
be the supremum, over the exact nested families of
Theorem~\ref{thm:third-nested}, of their $\Lambda$-averaged power at
this level. We compare it to $V_\Lambda$, the maximum over measurable
randomized rejection fields $0\le u(t,r)\le1$ nondecreasing in $r$
and of exact size $a$ at every ratio. This last optimization is at
one level and allows zero and infinite critical radii.

Elliott, M\"uller and Watson \cite[Section~5.1]{ElliottMullerWatson}
use mixtures of null distributions to bound weighted average power and
construct nearly optimal Behrens--Fisher tests under a size bound.
Here the null rejection probability must equal $a$ at every positive
variance ratio. The admissible families defining $S_\Lambda$ must also
give nested central intervals at all levels.

\begin{theorem}[Bounds for designated and weighted power]
\label{thm:weighted-power-bounds}
These quantities satisfy
\[
 \int B_{m,h}(a)\,d\Lambda\ \le\ S_\Lambda\ \le\ V_\Lambda
       \ <\ \int B_{d,h}(a)\,d\Lambda .
\]
If $\max(n_1,n_2)\ge3$, one exact nested family has power strictly
greater than $B_{m,h}(a)$ simultaneously at every $0<a<1$, every
$\theta>0$ and every $h\ne0$. Thus the first inequality is strict
for every stated weighting. This family also has standardized expected
half-width strictly below $b_mq_m(a)$ at each interior ratio and level.
For a point mass at $(\theta_0,h)$ with $h\ne0$, a strictly
positive gap from $B_{d,h}(a)$ already follows by enforcing size at
$\theta_0$ and at two additional ratios.
\end{theorem}

\begin{proof}
For the lower bound at $(2,2)$ use Theorem~\ref{thm:two-uniform-approximation}
and let $\varepsilon\downarrow0$. In every other design the unjittered
seed of Corollary~\ref{cor:simultaneous-minimax-attainment} has power
$B_{m,h}(b)$ at every level $b$. Let $X$ be the compact metrizable
weak-star closure of the strict states $u_*+Tk$ with nonpositive
potential in that corollary. Its binary continuity points form a
residual set. For $0<e<a$ write
\[
 A_u(a,\theta,h;e)=\frac1e\int_{a-e}^a\int_\Omega
     u(t,r,b)f_{\theta,h}(t,r)\,dt\,dr\,db .
\]
For each compact subset $K$ of the triples $(a,\theta,h)$ with
$0<a<1$, $\theta>0$ and $h\ne0$, let $O_K$ contain the states in
$X$ for which every point of $K$ has some $0<e<a$ satisfying
$A_u(a,\theta,h;e)>B_{m,h}(a)$. This set is open in $X$. For fixed
$e$, the test kernel in the integral is jointly $L^1$-continuous in
$(a,\theta,h)$ where $a>e$: the level indicator is continuous in
$L^1$, and the model densities are pointwise continuous and normalized.
The pairing is therefore jointly continuous in $u$ and these parameters
on the bounded state space. The Student power is continuous as well.
Finitely many parameter neighborhoods witnessing the strict inequality
cover $K$ and give a common neighborhood of $u$ in $O_K$.

To prove density, start at any strict state. Add a smooth nonpositive
potential $k_1(t,r,b)$ compactly supported in the open fractional band,
strictly negative on a spatial open set at each level in the projection
of $K$. Such a potential is a finite sum of negative bumps since every
level has a nonempty open fractional band and the level projection is
compact. Scale the addition arbitrarily small. Positive lower bounds
for the extended derivatives and the state margins on its compact
support preserve the strict state inequalities. The inverse-moment
budget is strict and its kernel is integrable on that support.
The starting state's power is at least the seed power at every level.
At each point of $K$ the added power gain is
\[
  C_\theta\int k_1(t,r,a)\,\mathcal M K_{\theta,h}(t,r)\,dt\,dr>0
       \qquad(h\ne0)
\]
by Theorem~\ref{thm:maximin-power}. This gain is continuous in the
level, so sufficiently short averages still exceed $B_{m,h}(a)$ at
each point of $K$. The perturbed state belongs to $O_K$.

Exhaust the parameter domain by countably many compact sets. Baire's
theorem gives a binary continuity point in every corresponding $O_K$
simultaneously. Its exact nested representative has power at $a$ at
least $A_u(a,\theta,h;e)$, by averaging from below. This proves the
simultaneous strict power bound. Integrate it in $h$ using the identity
$2\mathbb E_\theta[H_a/\sqrt V]=\int_{\mathbb R}(1-\pi_H(\theta,h))\,dh$
from Section~\ref{sec:two-two-rigidity}, whose Tonelli argument holds
at every sample size. This proves the strict expected-width bound.

Write $\lambda=\theta/(1+\theta)$ and fix $\lambda_0\in(0,1)$.
When the variance share is known to be $\lambda_0$, the level-$a$
oracle rejects for
\[
 Y_0=\frac{|D-\delta|}{\sqrt{[U/\lambda_0+W/(1-\lambda_0)]/d}}>
 q_d(a).
\]
At that share $Y_0$ has the folded noncentral Student law $|T_d(h)|$.
Moreover $Y_0$ and the residual proportion
$(U/\lambda_0)/(U/\lambda_0+W/(1-\lambda_0))$ determine $(t,r)$;
the proportion is independent of $Y_0$ under both hypotheses.
The folded likelihood ratio $L(Y_0)$ at any $h\ne0$ is strictly
increasing by the density-ratio calculation in
Theorem~\ref{thm:maximin-power}. Thus the oracle decision $u_{\rm or}$
is the unique power maximizer at that share, up to null sets.

To quantify the cost of similarity, let $F_d$ be the distribution
function of $|T_d(0)|$, and $J\sim\operatorname{Beta}(\nu_1/2,\nu_2/2)$.
Beta--gamma factorization shows that the oracle's null coverage at
another variance share $\lambda$ is
\[
 C(\lambda)=\mathbb E F_d\!\left(q_d(a)
  \sqrt{\frac{\lambda}{\lambda_0}J+
        \frac{1-\lambda}{1-\lambda_0}(1-J)}\right).
\]
The map $x\mapsto F_d(q_d(a)\sqrt x)$ is strictly concave on $x>0$,
and the affine expression has nonzero slope almost surely.
Therefore $C$ is strictly concave. Take two shares
$\lambda_\pm=\lambda_0\pm e\in(0,1)$, $e>0$, and put
$\Delta=C(\lambda_0)-[C(\lambda_-)+C(\lambda_+)]/2>0$.
Denote their null quotient densities by $f_\pm$ and the original null
density by $f_0$. The density ratio $(f_-+f_+)/(2 f_0)$ is bounded by
some finite $M$: in \eqref{eq:nested-density} the common factor $b$
cancels and each affine denominator has strictly positive coefficients.
Any test $u$ exact at these three shares satisfies
$\mathbb E_0|u-u_{\rm or}|\ge\Delta/M$, by comparison with the
two-null mixture. Set $k_0=L(q_d(a))$. Choose $\eta>0$ with
$\Pr_0(|L(Y_0)-k_0|\le\eta)\le\Delta/(2M)$, possible since the
null distribution of $L(Y_0)$ is continuous. Exactness at
$\lambda_0$ gives the Neyman--Pearson loss identity
\[
 B_{d,h}(a)-\pi_u(a,\theta_0,h)
 =\mathbb E_0\!\left[|u-u_{\rm or}|\,|L(Y_0)-k_0|\right]
 \ \ge\ \eta\Delta/(2M)>0,
 \qquad \theta_0=\lambda_0/(1-\lambda_0).
\]
Finally $V_\Lambda$ is attained by weak-star compactness, as detailed
below. At a maximizing field the pointwise loss is strictly positive
for all $h\ne0$. Its integral is positive for the stated weights.
\end{proof}

\begin{proposition}[Finite-constraint formula for the randomized upper bound]
\label{prop:weighted-power-dual}
Write $w=\int f_{\theta,h}\,d\Lambda(\theta,h)$ and take any dense
sequence $\theta_i>0$. Let $f_i=f_{\theta_i,0}$. Then $V_\Lambda$
is the decreasing limit, as $j\to\infty$, of
\[
 \inf_{z\in\mathbb R^j}\left\{
 a\sum_{i=1}^j z_i+
 \int_0^\infty\sup_{0\le g\le\infty}
      \int_g^\infty \left(w(t,r)-\sum_{i=1}^jz_i f_i(t,r)\right)
           \,dr\,dt\right\}.
\]
Thus each finite $j$ and each vector $z$ gives an upper bound for
the power of every exact nested central procedure. For each finite
$j$, the infimum displayed above is also the power of a deterministic
central threshold exact at those $j$ ratios, allowing thresholds zero
and infinity.
\end{proposition}

\begin{proof}
Let $K$ be the weak-star compact convex set of fields taking values
in $[0,1]$ with distributional $r$ derivative nonnegative. Take
Lebesgue measure on $\Omega$, so the model densities and $w$ belong
to $L^1$. The field $u\equiv a$ is feasible. For $j$ constraints
the maximum of $\int u w$ is attained on a closed subset of $K$.
Its value equals
\[
 \inf_{z\in\mathbb R^j}\sup_{u\in K}
 \left[\int u w+\sum_{i=1}^j z_i\left(a-\int u f_i\right)\right]
\]
by the compact-convex minimax theorem for a continuous affine payoff.
For almost every $t$, a monotone $u(t,\cdot)$ is a mixture of upper-ray
indicators, including the constant decisions. Their supremum against
the signed radial density is the supremum of its tail integrals.
This pointwise supremum can be integrated: the tails are continuous
in $g$ and may be tested on a countable dense set including the
endpoints. Selecting the maximizer among the first $k$ candidates
measurably and letting $k\to\infty$ gives the displayed expression
by domination by the integral of the absolute signed density.

For finite $j$, choose an extreme point $u$ of the compact convex
set of maximizers. If $u$ is fractional on a set of positive measure,
put $F(x)=x(1-x)$ and partition the $t$ values with a positive-measure
fractional radial section into $j+2$ sets $E_k$, each of positive
measure. The $j+2$ vectors
$\int_{E_k\times(0,\infty)}F(u)(f_1,\ldots,f_j,w)\,dt\,dr$
in $\mathbb R^{j+1}$ are linearly dependent. Take corresponding
coefficients $c_k$, scaled so $\max_k|c_k|=1$, and set
$c(t)=\sum_k c_k\mathbf1_{E_k}(t)$. The distinct fields
$u\pm c(t)F(u)$ have the same sizes and power as $u$. They remain
in $K$, since both maps $x\mapsto x\pm c(t)F(x)$ are increasing
on $[0,1]$ and fix its endpoints. This contradicts extremality.
Hence $u$ is binary, and its monotone radial sections are upper rays
up to null sets. A measurable critical threshold is obtained by
integrating $1-u(t,r)$ over $r$, including the values zero and infinity.

The finite-constraint feasible sets decrease. Compactness and continuity
of $\int uw$ yield convergence of their maxima to the maximum over
their intersection. The null densities are continuous in $\theta$ in
$L^1$ by their pointwise continuity and normalization. Hence size
equality on the dense sequence enforces it for every positive ratio.
This proves the formula for $V_\Lambda$. It leaves open whether the
same value is reached, or even approached, by binary nested central
families at a prescribed variance ratio or under a given weighting.
\end{proof}

\subsection{Exact matching on finite grids with two observations per group}
\label{sec:two-two-finite-grid}
\begin{proposition}\label{prop:two-two-finite-grid}
Take any finite list of $K$ evaluations, each specifying either
power at a triple $(a,\theta,h)$ (including size at $h=0$), or
standardized expected half-width at $(a,\theta)$. When $n_1=n_2=2$,
one deterministic nested family matches the signed-residual Student
benchmark exactly at every listed evaluation. It can select one of
$|s_1-s_2|$ and $s_1+s_2$ using at most $K$ cutpoints of the observed
ratio $t$, then multiply the selected scale by $q_1(a)$ at every level.
\end{proposition}
\begin{proof}
Let $L_-(t),L_+(t)$ denote the conditional expected value of a listed
statistic given $t$ for the lower and upper residual scales respectively,
using that entry's parameters and level. For power the statistic is
the rejection indicator, and for length it is $H_a/\sqrt V$.
If $p_\theta$ is the marginal density of $t$, the signed density
$j(t)=p_\theta(t)(L_+(t)-L_-(t))$ belongs to $L^1(0,\infty)$.
Power is bounded. Both half-widths are bounded by
$q_1(a)(s_1+s_2)$, which has finite expectation at the given parameters.
The fair-sign benchmark averages the two conditional values.
Thus a common sign function $\sigma(t)\in\{-1,1\}$ selecting the
upper or lower scale matches all entries if
$\int\sigma(t)j_i(t)\,dt=0$ for $i=1,\ldots,K$.

Map $(0,\infty)$ monotonically to $(0,1)$ by $t\mapsto t/(1+t)$,
transporting the $K$ signed densities. The Hobby--Rice theorem gives
a common sign with at most $K$ changes. For completeness, in Pinkus's
proof \cite{Pinkus} a point $v\in S^K$ defines successive interval lengths
$v_1^2,\ldots,v_{K+1}^2$ and signs $\operatorname{sgn}(v_i)$.
The vector of the $K$ signed integrals is continuous by absolute
continuity of the integrals, also when a length vanishes. This map
$S^K\to\mathbb R^K$ is odd, so Borsuk--Ulam gives a zero. Use the
resulting sign at every level. On the common null line $t=1$, take
the upper scale to give positive width. Since $q_1(a)$ decreases with
$a$, the intervals are nested. The cutpoints may depend on the
entire finite list. Exactness over the whole parameter space does not
follow from matching any one such list.
\end{proof}

\section{Effective purification and certified approximation of the exact p-value}
\label{sec:fourth-effective}

This section makes the finite choices in the quantitative purification
effective. Its conclusions concern a computable element of $L^2$, computable
representatives on explicit high-probability layers, and finite-precision
evaluation with a proved probability of error. These conclusions are distinct
from an everywhere pointwise evaluation algorithm for a chosen representative.
No reasonable running-time bound is claimed.

\subsection{Notation and the computation model}

Let $\nu_i=n_i-1\geq1$, $p=\nu_1/2$, $q=\nu_2/2$, and
$N=p+q+1/2$. For testing a difference $\delta_0$, use
\[
 t=U/W,\quad r=(\overline X_1-\overline X_2-\delta_0)^2/W,
 \quad U=\nu_1S_1^2/n_1,\quad W=\nu_2S_2^2/n_2.
\]
Write $\theta=(\sigma_1^2/n_1)/(\sigma_2^2/n_2)$ and
$\Omega=((0,\infty)\setminus\{1\})\times(0,\infty)$.
The null density is
\[
 f_\theta(t,r)=C_\theta t^{p-1}r^{-1/2}
 [\theta^2+(1+t+r)\theta+t]^{-N},
 \quad
 C_\theta=\frac{\Gamma(N)\theta^{q+1/2}(1+\theta)^{p+q}}
 {\Gamma(p)\Gamma(q)\Gamma(1/2)}.
\]
Let $d\mu=f_1(t,r)dt\,dr\,da$ on $\Omega\times(0,1)$.
The null perturbation operator is $Th=\mathcal M^*h/b$, where
\[
 b=t^{p-1}r^{-1/2},\qquad
 \mathcal M^*h=t h_{tt}+(1-t+r)h_{tr}-r h_{rr}
                    +(2-N)(h_t-h_r).
\]
Integration by parts gives $\int(Th)f_\theta dt\,dr=0$.

Real inputs are supplied by rational approximations of prescribed accuracy.
A function is effectively smooth on compact sets if each derivative can be
evaluated, with a uniform error bound, on every specified rational compact
box in its open domain. All compactly supported functions below come with a
known rational compact support enclosure. Standard computable smooth bumps
are used. In particular their derivative bounds can be computed.

For the strictly positive seed, the quantitative iteration supplies
smooth states $u_j=u_0+Th_j$ with $0<u_j<1$ and
$(u_j)_r,(u_j)_a>0$. Each state has exact calibration at every level and
\begin{equation}
 \|\varphi-u_j\|_{L^2(\mu)}^2\leq e_j,
 \qquad
 e_j=\frac1{4+\gamma j}+2^{-j-1},\quad
 \gamma=\frac1{165888},
 \label{eq:effective-known-rate}
\end{equation}
where $\varphi$ is binary. Set
\[
 P_j(t,r)=\int_0^1(1-u_j(t,r,a))\,da.
\]
The exact p-value class $P$ therefore satisfies
\begin{equation}
 \int |P_j-P|^2 f_1\,dt\,dr\leq e_j.
 \label{eq:effective-P-rate}
\end{equation}
We now justify that the choices producing this sequence can be performed by
algorithms, rather than treating the frequencies as inaccessible choices.

\subsection{Effective control of the nuisance-parameter endpoints}

Normalize $V=\sigma_1^2/n_1+\sigma_2^2/n_2=1$, and take independent
$A\sim\chi^2_{\nu_1}$ and $B\sim\chi^2_{\nu_2}$. Then
\[
 T_\theta=\theta A/B,\qquad W_\theta=B/(1+\theta)\leq B.
\]
Put $s=1/4$ and
\[
 M_+=\frac{\Gamma(p+s)\Gamma(q-s)}{\Gamma(p)\Gamma(q)},
 \qquad
 M_-=\frac{\Gamma(p-s)\Gamma(q+s)}{\Gamma(p)\Gamma(q)}.
\]
These are finite computable constants for every $n_i\geq2$.
For $0<\ell<u<\infty$, Markov's inequality gives the explicit bounds
\begin{equation}
 \Pr\{T_\theta\in[\ell,u]\}
 \leq M_+(\theta/\ell)^{1/4},\qquad
 \Pr\{T_\theta\in[\ell,u]\}
 \leq M_-(u/\theta)^{1/4}.
 \label{eq:effective-theta-tails}
\end{equation}
The first is useful at zero and the second at infinity.

Here is an explicit density useful for computing the compact cost kernels:
\begin{equation}
 q_\theta(t,w)=
 \frac{(1+\theta)^{p+q}}{2^{p+q}\Gamma(p)\Gamma(q)\theta^p}
 t^{p-1}w^{p+q-1}
 \exp\left\{-\frac{(1+\theta)(t+\theta)}{2\theta}w\right\}.
 \label{eq:effective-tw-density}
\end{equation}
In particular, its integrals against $w^v$ are explicit gamma integrals.

\begin{lemma}[Computable uniform compact cost bounds]
\label{lem:effective-uniform-cost}
For a known compact support $K\subset\Omega\times(0,1)$, the changes
of the tail, exponential-width, and squared-width-risk costs caused by a
computably smooth perturbation supported in $K$ are computable real numbers;
the latter two changes are computable functions of $\theta$. Their suprema
over all $\theta>0$ are computable. This applies to every finite state and
candidate packet in the quantitative construction.
\end{lemma}

\begin{proof}
The tail cost changes by one compact integral against a computable smooth
coefficient. Its seed value is one, with the seed used consistently in its
two logarithmic-derivative fractions.

For the other two costs, their changes are compact integrals against
the kernels obtained from \eqref{eq:effective-tw-density}. On $K$, the
exponential-cost kernel is bounded, after integration in $w$, by an
expectation involving $C\sqrt B e^{C\sqrt B}$. The signed derivative
kernel of the squared-width cost is bounded similarly by $C(B+\sqrt B)$.
Here and below the constants can be computed from $K$, the finite state,
and the sample sizes. Their second moments have computable upper bounds.
For example,
\[
 \mathbb E[B e^{2C\sqrt B}]
 \leq e^{4C^2}\mathbb E[B e^{B/4}]
 =e^{4C^2}\nu_2\,2^{\nu_2/2+1}.
\]
Thus Cauchy--Schwarz and \eqref{eq:effective-theta-tails} give a
computable bound $C_K\theta^{1/8}$ at zero and
$C'_K\theta^{-1/8}$ at infinity for the absolute changes. These bounds
are uniform on every prescribed bounded collection of compact perturbations.

On a compact positive $\theta$ interval, the kernels and their parameter
derivatives can be computed uniformly. Integrals in $w$ can be truncated
effectively: the inequality
$-cw+C\sqrt w\leq-cw/2+C^2/(2c)$ reduces their tails to gamma tails.
Derivatives introduce only finitely many additional polynomial factors.
Compact integration and a parameter mesh with a derivative bound therefore
compute the maximum to any prescribed error. The explicit endpoint bounds
reduce the full supremum to this compact calculation, up to any required
error. The limiting value of each compact change at both endpoints is zero.

The exponential seed cost is computable by the same Gaussian-tail bounds.
For the efficient seed, the risk baseline $R_m$ is also computable: its
integrand is computable on compact level intervals and bounded by
$256+2a^4z_a^2$. Its integral over $0<a<\eta$ is at most
$256\eta+2\eta^4$, while the other endpoint has a computable bound
tending to zero. Thus the constants in the strict budgets are computable
as well. Alternatively, in the risk budget $\mathcal R<R_m+1/m$, the
common baseline cancels and it is enough to compute the supremum of the
compact changes.
\end{proof}

\subsection{An effective frequency search}

\begin{theorem}[Computable $L^2$ purification]
\label{thm:effective-L2}
For each pair of integer sample sizes, the quantitative nested purification,
including the exponential and squared-width costs of Section~\ref{sec:third-efficiency}, can be
performed with uniformly computable finite states $u_j$. Consequently its
exact p-value is a computable element of $L^2(f_1dt\,dr)$, with the explicit
modulus \eqref{eq:effective-P-rate}. This asserts computability of an
almost-everywhere equivalence class.
\end{theorem}

\begin{proof}
We first give the effective choices and their termination arguments for
the strictly positive folded-normal seed.

First, the folded-normal multi-contrast seed is effectively smooth on
compact sets. Uniform sphere integration can be written in ordinary
spherical coordinates on compact angular rectangles, with computable
trigonometric densities; the zero-dimensional spheres are finite sums.
The apparent singularity at a zero residual norm
is removed by the flat folded-normal tail. Derivative bounds there reduce
to bounds for $x^{-k}e^{-c/x}$, whose maxima are explicit. Away from zero
all expressions are ordinary smooth compositions. The calibration
$c_m(a)$ is computable by bracketing the strictly decreasing computable
tail probability. For clarity, this probability is the smooth integral
$\mathbb E[2\{1-\Phi(cJ_mS_m)\}]$, rather than an integral of a
discontinuous indicator. Its derivative in $c$ is strictly negative;
effective compact positivity of its absolute value gives computable
derivatives of the inverse on compact level intervals. Gaussian and
chi-square truncation bounds make these integral computations effective.

The seed's radial endpoint limits are effective on any given compact
$(t,a)$ set. Search over rational radii until certified compact suprema
and infima put the seed below or above the desired value cutoff. The
uniform endpoint limits prove that these searches halt. Effective compact
positivity likewise supplies a positive rational lower bound for
$2x(G_m)_x$ on the compact set used in the log-scale ramp construction.
Thus the level ramps can be chosen with computable widths and known
compact supports.

Next, the defect $I_j=\int u_j(1-u_j)d\mu$ is computable. The integrand
is bounded and computable on compact sets. An effective exhaustion of
the reference probability space follows from chi-square-ratio quarter
moments for the two tails of $t$ and $r$, the beta-prime density on a
small strip around $t=1$, and the length of omitted level intervals.
These observations compute the global integral. Strict subsolutions
have $I_j>0$, so a search for a positive rational lower bound terminates.

Choose the value and spatial cutoffs effectively by compact exhaustion;
one may use a rational value cutoff smaller than $I_j/8$. The amplitude
and log-scale ramp arguments retain the same lower energy estimates.
The support of the resulting packet has a computable compact enclosure:
outside the previous potential support the state is exactly the seed,
whose effective endpoint bounds confine the fractional-value band.

For a candidate integer frequency $k$, every required strict inequality
is semidecidable by certified approximation. Positivity of the two
derivatives is checked on the packet support by compact derivative
bounds. Outside that support the preceding verified state is unchanged.
The cost bounds are semidecidable by
Lemma~\ref{lem:effective-uniform-cost}. Packet energy and the finitely many
inner products against earlier states are compact computable integrals.
Use strict versions of the requirements
\[
 \|v\|_2^2>\kappa^2I_j^2/16,\qquad
 |\langle u_i,v\rangle|<
 \min\{2^{-j-3},\kappa^2I_j^2/64\}\quad(0\leq i\leq j),
 \qquad \kappa=1/72.
\]
There is room for the first strict inequality: the limiting packet energy
is at least $\kappa^2I_j^2/8$. All sufficiently large frequencies satisfy
every strict requirement, as proved in the packet construction.

\emph{Dovetail} the finite-certificate searches over integer frequencies.
An unsuccessful candidate, including a possible equality case, is never
allowed to block later candidates. Eventually a successful certificate
is found. This supplies a total algorithm for the next finite state.
Induction computes every $u_j$ and retains the same defect and Cauchy
estimates, hence \eqref{eq:effective-known-rate}.

Finally, $P_j$ is computable on compact subsets of $\Omega$: omit level
intervals of total length at most the desired error, integrate on the
remaining compact interval, and use $0\leq u_j\leq1$ on the omitted part.
It is also a computable $L^2$ element by the effective reference-measure
exhaustion. Equation~\eqref{eq:effective-P-rate} gives an effective Cauchy
name for $P$ in $L^2$.
\end{proof}

This is a termination proof, not a practical complexity estimate. The
required frequencies, derivative bounds, expression sizes, and stage indices
may be very large. Only the modest finite example below is implemented here.

\subsection{Effective high-probability layers}

Choose a computable increasing sequence of indices $j_\ell$ such that
$e_{j_\ell}\leq2^{-6\ell-8}$ and put $Q_\ell=P_{j_\ell}$.
Define effectively open subsets of $\Omega$ by
\[
 O_\ell=\{|Q_{\ell+1}-Q_\ell|>2^{-2\ell}\},
 \qquad U_n=\bigcup_{\ell\geq n}O_\ell.
\]
The openness is effective because the finite functions are computable and
continuous on this domain. Chebyshev's inequality and
\eqref{eq:effective-P-rate} give
\[
 \mu_0(O_\ell)\leq2^{-2\ell-6},\qquad
 \mu_0(U_n)\leq\tfrac43\,2^{-2n-6}<2^{-2n-4},
 \qquad d\mu_0=f_1dt\,dr.
\]
On $\Omega\setminus U_n$ the sequence is uniformly Cauchy from index $n$,
and its limit obeys
\begin{equation}
 |P-Q_L|\leq\sum_{\ell\geq L}2^{-2\ell}
                 =\tfrac43\,2^{-2L}\qquad(L\geq n),
 \label{eq:effective-layer-error}
\end{equation}
for the version defined by this limit. That version agrees with the
$L^2$ class almost everywhere. Given a layer index $n$ and a point promised
to be outside $U_n$, \eqref{eq:effective-layer-error} is a deterministic
pointwise computation rule. These are the usual kinds of layers used in
effective measure theory \cite{HoyrupRojas}.

The construction does not give an algorithm that recognizes a valid layer
for every supplied point. Such recognition would require additional
information. Nor does an $L^2$ name determine values on a null set.
The right-continuous monotone version used for confidence intervals is an
almost-everywhere version; this argument does not make every exceptional-set
repair pointwise computable. More generally an $L^2$-computable function can
have no everywhere continuous representative, as the indicator of a half
interval demonstrates. Everywhere Type-2 computability is therefore not a
consequence of $L^2$ computability. No specific impossibility theorem about
all representatives of the present $P$ is asserted here.

\subsection{Finite-precision certificates without knowing the nuisance parameters}

For $I_k=[2^{-k},2^k]$, $k\geq1$, use the bound
\begin{equation}
 \sup_{\theta\in I_k,\ t,r>0}\frac{f_\theta(t,r)}{f_1(t,r)}
 \leq B_k,\qquad B_k=2^{\lceil k\max(p,q)+1/2\rceil}.
 \label{eq:effective-density-box}
\end{equation}
In fact the exact supremum over $t,r$ at fixed $\theta$ is
$\theta^{-p}\sqrt{2/(1+\theta)}$ for $\theta\le1$ and
$\theta^q\sqrt{2\theta/(1+\theta)}$ for $\theta\ge1$.
To see this, maximize the ratio of the affine forms $2+2t+r$ and
$\theta(1+\theta)+(1+\theta)t+\theta r$ in
\eqref{eq:nested-density}. Its supremum is the largest ratio of
corresponding coefficients, approached at $t,r\downarrow0$ in the
first case and at $t\to\infty$ with $r$ fixed in the second.

\begin{proposition}[A uniform null-model evaluation certificate]
\label{prop:effective-null-certificate}
For rational $0<\varepsilon,\delta<1$, finite computations give an
approximation $\widehat P_{\varepsilon,\delta}$ with
\[
 \sup_{\theta>0}
 \Pr_\theta\{|\widehat P_{\varepsilon,\delta}-P|>\varepsilon\}
 \leq\delta.
\]
The variance ratio need not be known. This is a sampling-probability
certificate, not a declaration of deterministic accuracy at every datum.
The evaluation procedure is defined on $\Omega$; the omitted observations
form a null event under every model considered here.
\end{proposition}

\begin{proof}
Let $q_-,q_+$ be the $\delta/4$ and $1-\delta/4$ quantiles of $A/B$.
The computable interval $C(t)=[t/q_+,t/q_-]$ covers $\theta$ with
probability $1-\delta/2$. For each integer $k\geq1$, allocate
$\delta_k=\delta2^{-k-1}$ and choose a computable stage $j_k$ with
\[
 B_ke_{j_k}\leq(\varepsilon/2)^2\delta_k.
\]
Given the data, choose any $k$ for which $C(t)$ is strictly inside $I_k$,
and compute $P_{j_k}(t,r)$ to absolute error at most $\varepsilon/2$.
Such a finite $k$ always exists. Strict interval containment can be
certified from sufficiently accurate rational enclosures; no equality
test on real numbers is required.

If $\theta\in C(t)\subset I_k$, an error greater than $\varepsilon$
requires $|P_{j_k}-P|>\varepsilon/2$. For every fixed $k$ containing
$\theta$, its probability is at most $\delta_k$ by
\eqref{eq:effective-P-rate} and \eqref{eq:effective-density-box}.
The union bound over all such $k$, together with the confidence-interval
failure probability, is at most
$\delta/2+\sum_{k\geq1}\delta_k=\delta$.
This proves the bound despite the data-dependent stage choice.
In fact the good event makes \emph{every} admissible choice of $k$
accurate, so the statement is unaffected by which valid containment
certificate is found first.
For the probabilistic statement one may use any measurable selection
of the certified choices. The simultaneous good event also covers
interval-arithmetic implementations that return different admissible
indices from different input enclosures.
\end{proof}

The result can be extended to all mean differences, not just null models.
Write $h=((\mu_1-\mu_2)-\delta_0)/\sqrt V$ and let $f_{\theta,h}$ be
the noncentral quotient density. Conditional on $(t,r)$ in the central
model, $W$ has a gamma distribution with shape $N$ and rate
\[
 \Lambda=\frac{t}{2\tau_1^2}+\frac1{2\tau_2^2}+\frac r2\geq r/2
 \quad(V=1).
\]
The two signs of the normal numerator give the following sharp change of
measure. Put $d=2N-1=\nu_1+\nu_2$, $s=\sqrt{r/(2\Lambda)}\le1$,
and let $Z$ denote a standard normal. Since $\sqrt{2\Lambda W}$
conditionally has the $\chi_{2N}$ law,
\begin{align*}
 \frac{f_{\theta,h}(t,r)}{f_{\theta,0}(t,r)}
 &=e^{-h^2/2}\mathbb E\cosh(hs\chi_{2N})\\
 &\le e^{-h^2/2}\mathbb E\cosh(h\chi_{2N})
 =\frac{\mathbb E|Z+h|^d}{\mathbb E|Z|^d}\le(1+|h|)^d .
\end{align*}
The equality on the second line follows by reflecting the chi integral
to the real line and completing the square. The last inequality follows
from the $L^d$ triangle inequality and $\|Z\|_d\ge\|Z\|_2=1$.
For every fixed $t,\theta>0$, $s\to1$ as $r\to\infty$, so the
normal-moment ratio is the exact supremum over the observations.
It grows as $|h|^d/\mathbb E|Z|^d$ as $|h|\to\infty$.
On $I_k\times[-2^l,2^l]$ we may therefore take the computable bound
$D_{kl}=B_k(1+2^l)^d$.

An observable confidence box for $(\theta,h)$ is obtained as follows.
Use a variance-ratio interval with failure probability $\delta/6$.
Let $Q_i$ be the $(1-\delta/12)$ chi-square quantile with $\nu_i$
degrees of freedom and put
\[
 V_L=\frac{\nu_1S_1^2}{n_1Q_1}
       +\frac{\nu_2S_2^2}{n_2Q_2},\qquad
 H_{\rm obs}=\frac{|\overline X_1-\overline X_2-\delta_0|}{\sqrt{V_L}}
                    +\Phi^{-1}(1-\delta/12).
\]
With probability at least $1-\delta/2$, the ratio interval contains
$\theta$, $V\geq V_L$, and the standardized error of the mean difference
has absolute value at most $\Phi^{-1}(1-\delta/12)$. On this event
$|h|\leq H_{\rm obs}$.
Choose any dyadic box containing this observed box, allocate
$\delta_{kl}=\delta2^{-k-l-1}$, and take
$D_{kl}e_{j_{kl}}\leq(\varepsilon/2)^2\delta_{kl}$.
The same union-bound argument proves
\begin{equation}
 \sup_{\mu_1,\mu_2\in\mathbb R,\ \sigma_1,\sigma_2>0}
 \Pr\{|\widehat P_{\varepsilon,\delta}-P|>\varepsilon\}\leq\delta,
 \label{eq:effective-all-model-certificate}
\end{equation}
Equivalently one may write the
supremum over all $\theta>0$ and $h\in\mathbb R$.

\paragraph{A single-valued continuous approximation.}
The choice of a certified box can also be replaced by a continuous
partition of unity. This supplies a single-valued computable real
function, rather than an output whose selected stage may depend on the
particular rational name of the input.
Write the observable ratio interval just used as $[C_-,C_+]$ and set
\[
 R=\max\{1,\log_2 C_+,-\log_2 C_-,\log_2 H_{\rm obs}\},
 \qquad
 w_k(R)=\max\{0,1-|R+2-k|\},\quad k\geq1.
\]
Here $H_{\rm obs}>0$. All quantities are computable and continuous
functions of the observations on the stated domain. They are also
functions of $(t,r)$ alone: in the expression for $H_{\rm obs}$,
\[
 \frac{|\overline X_1-\overline X_2-\delta_0|}{\sqrt{V_L}}
       =\sqrt{\frac{r}{t/Q_1+1/Q_2}}.
\]
The nonnegative weights sum to one. At most two are nonzero, and
$w_k(R)>0$ implies $k>R$, so the box
$I_k\times[-2^k,2^k]$ strictly contains the observed confidence box.

For these diagonal boxes put
\[
 D_k=B_k(1+2^k)^d,\qquad
 \delta_k=\delta2^{-k-1},
 \qquad
 D_ke_{j_k}\leq(\varepsilon/2)^2\delta_k,
\]
and define the single-valued function
\begin{equation}
 \widetilde P_{\varepsilon,\delta}(t,r)
       =\sum_{k\geq1}w_k(R(t,r))P_{j_k}(t,r).
 \label{eq:effective-continuous-approximation}
\end{equation}
The sum is locally finite, hence continuous. It is computable without
testing equality or taking the integer part of a supplied real number:
compute a rational upper bound for $R$, select an integer $K>R+3$,
and evaluate the finite sum with $k\leq K$ to the desired error.
All later weights are exactly zero, whether or not their vanishing is
separately recognized by the evaluator.

On the simultaneous good event used above, every index with positive
weight has $|P_{j_k}-P|\leq\varepsilon/2$. Therefore
\[
 \sup_{\theta>0,\ h\in\mathbb R}
 \Pr_{\theta,h}\{
       |\widetilde P_{\varepsilon,\delta}-P|>\varepsilon/2\}
       \leq\delta/2+\sum_{k\geq1}\delta_k=\delta.
\]
A finite numerical evaluation of
\eqref{eq:effective-continuous-approximation} to absolute error
$\varepsilon/2$ thus satisfies
\eqref{eq:effective-all-model-certificate}. This strengthens the
certificate by making its approximating real function independent of
the representation of the input. Different rational outputs within a
requested error tolerance are simply approximations to this same
function.

Taking $\varepsilon_s=2^{-s}$ and $\delta_s=2^{-2s}$ gives finite
computable approximations that converge pointwise to $P$ almost surely
under every Gaussian model. The probability that any error exceeds its
target from stage $s=n$ onward is at most
$\sum_{s\geq n}2^{-2s}=\tfrac43\,2^{-2n}$, uniformly over the models.
This still does not identify the last exceptional stage at a given datum.
Under a null model, a single certified approximation also satisfies
\[
 \sup_{0<a<1}|\Pr(\widehat P_{\varepsilon,\delta}\leq a)-a|
       \leq\varepsilon+\delta.
\]
Its finite-stage test is consequently approximately calibrated with a
proved bound. Exact nonrandomized calibration belongs to the limit.

\begin{proposition}[A fixed finite stage has a uniform error floor]
\label{prop:fixed-stage-floor}
For the iteration started from $u_0$ in Section~\ref{sec:third-nested}
and its exactly uniform limit $P$, there is a $c>0$ depending only on
the sample sizes such that every finite iterate satisfies
\[
 \liminf_{\theta\downarrow0}\|P_j-P\|_{L^2(f_\theta)}\ge c .
\]
The same bound holds if the data select among a fixed finite collection
of iterates, or select a convex combination of that collection.
\end{proposition}
\begin{proof}
Each finite iterate differs from the seed only on a compact set of
observed ratios $t$. A finite union of these sets is bounded away
from zero. On a common null-model coupling take $A,B$ as in
Section~\ref{sec:third-moments} and $Z\sim N(0,1)$ independent. Then
$t=\theta A/B\to0$ and $r=(1+\theta) Z^2/B\to Z^2/B$ almost surely.
Hence every finite collection eventually gives the same seed value
$\int_0^1(1-u_0(t,r,b))\,db$.

Write $A_0(\lambda)$ for the strictly decreasing calibration function
$A(\lambda)$ of Section~\ref{sec:third-nested}. Take an independent
$E\sim{\rm Exp}(1)$ and independent directions $\xi,\eta$ as in the seed.
At each datum the seed value is the conditional mean of
$A_0(r/(Q_t E))$: its conditional distribution function at $b$
is $u_0(t,r,b)$ by the definition of $\lambda(b)$. As $t\to0$ in
this coupling, $Q_t\to\eta^2>0$ almost surely. Bounded convergence
therefore gives the limiting seed value $Y=\mathbb E[L\mid B,Z]$, where
\[
 L=A_0\!\left(\frac{Z^2}{B\eta^2 E}\right).
\]
Since $\sqrt B\,\eta$ is standard normal independent of $Z,E$,
$\Pr(L\le b)=A_0(\lambda(b))=b$. Conditional on almost every $B,Z,\eta$,
the exponential variable gives $L$ strictly positive conditional
variance. Thus $\mathbb E Y=1/2$ and $\operatorname{Var}(Y)<1/12$.
Every finite selection converges in mean square to $Y$ under the coupling.
Since $\|P-1/2\|_{L^2(f_\theta)}=1/\sqrt{12}$ at each $\theta$, the
reverse triangle inequality proves the assertion with
$c=1/\sqrt{12}-\sqrt{\operatorname{Var}(Y)}>0$.
\end{proof}

Thus an implementation using this sequence that certifies arbitrarily
small errors uniformly in the nuisance parameter must allow arbitrarily
large stage indices. The observable boxes above do so. Their
polynomial density bounds control the stage selection. The cost of
finding and evaluating the packets at a selected stage remains open.

\subsection{A direct bracket for an exactly calibrated optimal family}
\label{sec:direct-bracket}

\begin{proposition}\label{prop:direct-bracket}
Suppose $\max(n_1,n_2)\ge3$. Label the group with fewer observations
first, interchanging $(t,r)$ with $(1/t,r/t)$ if necessary. Put
$m=\nu_1$, $d_+=\sqrt t+1$, and let $d_-=|\sqrt t-1|$ if
$\nu_1=\nu_2$ and $d_-=\max(\sqrt t-1,0)$ otherwise. Write
\[
 A_m(d,r)=I_{d^2/(d^2+r)}(m/2,1/2),\qquad A_m(0,r)=0 ,
\]
where $I$ is the regularized incomplete beta function. The family
in Corollary~\ref{cor:simultaneous-minimax-attainment} admits a
representative satisfying, for every $t,r>0$,
\[
 A_m(d_-,r)\le P(t,r)\le A_m(d_+,r).
\]
For $d_->0$ the difference of the endpoints is at most
$2 f_m(1)\log(d_+/d_-)$, where $f_m$ is the Student $t_m$ density.
\end{proposition}
\begin{proof}
Every approximating field equals zero when $r/q_m(a)^2<d_-^2/m$
and equals one when $r/q_m(a)^2>d_+^2/m$. Both plateaux pass to
the weak-star limit. Integrate in $a$ and take right limits in $r$.
The endpoints are the two-sided Student tails at $\sqrt{mr}/d_\pm$,
which have the stated beta form. On the common exceptional set of
$t$ slices choose the upper endpoint for all $r$. It decreases
continuously from one to zero and the replacement preserves all
model probabilities. Differentiation with respect to $\log d$ gives
$2z f_m(z)$, $z=\sqrt{mr}/d$. This is maximal at $z=1$.
\end{proof}

This pointwise bracket uses the representative just specified, including
$P(1,r)=A_m(d_+,r)$. The convention $1/(1+r)$ in
Theorem~\ref{thm:third-nested} is another choice on the same null line.
The bracket can certify a decision without computing any purification
step. For four observations per group, take $t=10000$ and $r=40000$.
The endpoints rounded outwards give $[0.039506863816,0.041544011779]$.
Every value in the bracket rejects at five percent. The bracket width
tends to zero uniformly in $r$ as $t\to\infty$, and also as $t\to0$
in balanced designs. On other inputs the bracket can be wide.

\subsection{An explicit finite rule for two observations per group}
\label{sec:periodic-sign}

Here $s_i=S_i/\sqrt{2}$ and $V=\tau_1^2+\tau_2^2$. For a positive
integer $K$, use the upper scale $s_1+s_2$ when
$\lfloor K\log_2 t\rfloor$ is even, and the lower scale $|s_1-s_2|$
otherwise. Multiply the selected scale by $q_1(a)$ to obtain the
half-width $H^K_a$. The associated score is
\[
 p_K(t,r)=\frac2\pi\arctan\frac{d_K(t)}{\sqrt r},
 \qquad d_K(t)\in\{\sqrt t+1,\,|\sqrt t-1|\},
\]
with the same choice. The upper choice at $t=1$ gives positive width.
Write $\pi_K(a,\theta,h)$ for its rejection probability.

\begin{theorem}\label{thm:periodic-sign}
With $\delta_K=\log(2)/(4\pi K)$, at every level, every positive
variance ratio, and every standardized departure,
\[
 |\pi_K(a,\theta,h)- B_{1,h}(a)|\le\delta_K,\qquad
 \left|\frac{\mathbb E_\theta H^K_a}{\sqrt V\,b_1 q_1(a)}-1\right|
       \le\frac{\log 2}{8K}.
\]
Both errors vanish at $\theta=1$. For every $\theta>0$,
$\min\{2p_K,p_K+\delta_K,1\}$ is a valid (superuniform) p-value.
\end{theorem}
\begin{proof}
Represent $(s_1,s_2)=R(\tau_1\cos\phi,\tau_2\sin\phi)$ where
$R\sim\chi_2$ and $\phi$ is uniform on $(0,\pi/2)$, independent of
$R$ and of the normal numerator. The fair random choice of upper or
lower scale gives the signed Student benchmark. Indeed, independent
fair signs on the two folded normals give a difference with law
$N(0,V)$ independent of the numerator.

Given $R$ and the numerator, the two decisions differ on an interval
of angles up to endpoints. The absolute difference of the two
coordinates is the absolute value of a strictly decreasing function,
and their sum is positive and concave. The two decisions differ on
the intersection of a sublevel set of the first function in absolute
value and a superlevel set of the sum. In the coordinate
$x=\log(s_1/s_2)$ the angular density is
$w(x)=1/[\pi\cosh(x-\log(\tau_1/\tau_2))]$. The sign $\sigma(x)$
which selects the scale has mean zero and period $L=\log(2)/K$.
It has a periodic primitive of supremum norm $L/4$ after centering.
For any interval $I$, $w\mathbf1_I$ has total variation at most
$2/\pi$. Integration by parts therefore bounds the difference from
the fair-sign rejection probability by $(1/2)(L/4)(2/\pi)=\delta_K$.

For length the corresponding signed integral is
$q_1(a)\mathbb E R\int\sigma(x)w(x)
\min(\tau_1\cos\phi,\tau_2\sin\phi)\,dx$. The positive weight
vanishes at both ends. It is unimodal since in the angle coordinate
$w=2\sin\phi\cos\phi/\pi$ and the product with the minimum is
log-concave. Its maximum is at most
$\tau_1\tau_2/(\pi\sqrt V)\le\sqrt V/(2\pi)$, by bounding each
factor separately. Its total variation is twice its maximum.
Using $\mathbb E R/b_1=\pi/2$ proves the length estimate.
At equal scales, exchanging the two residual magnitudes preserves
their law and reverses $\sigma$ almost surely. Both differences from
the fair-sign benchmark then vanish.

Under the null the rejection probability at level $b$ is at most
$b+\delta_K$. It is also at most $2b$, since the selected indicator
is bounded by the sum of the two indicators, whose mean is $2b$.
Thus for $0<a<1$ the corrected score rejects precisely for
$p_K\le\max(a/2,a-\delta_K)$, with null probability at most $a$.
\end{proof}

The program \texttt{computations/scalar\_inference.py} uses Arb
interval arithmetic for both this finite rule and
Proposition~\ref{prop:direct-bracket}. At $(t,r,K)=(3,100,64)$ it
encloses the corrected score in $[0.047382676646,0.047382676647]$.
Theorem~\ref{thm:periodic-sign} gives a finite test with a uniform
bound on its size error. Exact similarity for all variance ratios
in Theorem~\ref{thm:third-nested} concerns its limiting statistic.

\subsection{An implemented finite step with rational certificates}

The following certificate uses exact rational arithmetic. The polynomial,
derivative bounds and rational checks are recorded below.
This example is a single randomized subsolution at $n_1=n_2=2$ and
$\alpha=1/2$; it does not evaluate the infinite purified limit.

Here $p=q=1/2$, $N=3/2$, and the rationalized scale seed is
\[
 u_0(t,r)=\frac{r(r+t+1)}{(r+t+1)^2-4t}.
\]
It is the conditional expectation of $E^2/(E^2+R^2)$ for independent
centered normals $E,R$ with equal variance, so its level is exactly
$1/2$ at every variance ratio. Let
\[
 f(x)=256x^4(1-x)^4\quad(0\leq x\leq1),
 \qquad f(x)=0\quad\hbox{otherwise},
 \qquad H(t,r)=f(t-2)f(r-1).
\]
This bump is $C^3$ after extension by zero. Define
$h=\epsilon bH$, $\epsilon=10^{-7}$, with $b=(tr)^{-1/2}$.
For this finite step $C^3$ regularity is enough for the two integrations
by parts and for a continuous first derivative of $Th$.
Direct expansion gives $Th=\epsilon v$, where
\[
 \begin{split}
 v={}&tH_{tt}+(1-t+r)H_{tr}-rH_{rr}
       +\left(\frac{t-1}{2r}-1\right)H_t
       +\left(1-\frac{1+r}{2t}\right)H_r\\
    &+\frac{1-3t+3r}{4tr}H.
 \end{split}
\]
The exact Bernstein-coefficient bounds for $f',f'',f'''$ are respectively
$1024/35$, $2048/5$, and $18432/5$. Rounding upward to $30,410,3687$
gives, on the support $[2,3]\times[1,2]$,
\[
 |v|\leq3011,\qquad |v_r|\leq237049/4.
\]
On the same box $u_{0,r}\geq1/108$. For example, in the original
two-term expression the term using $Q_-=(\sqrt t-1)^2$ has
$1/6<Q_-<1$ and $r+Q_-<3$.
The certificate therefore gives
\[
 (u_0+Th)_r\geq
 \frac1{108}-\frac{237049}{4\cdot10^7}
 =\frac{3599677}{1080000000}>0.
\]
Outside the support the seed is unchanged. The unchanged endpoint limits
and strict radial monotonicity imply $0<u_0+Th<1$.
Integration by parts gives exact calibration, without numerical quadrature.

For the fixed-level tail cost, the perturbation lies in $r\geq1$ and
$u_{0,r}/(1-u_0)\leq1/r\leq1$. Hence its cost is at most
\[
 1+3011\epsilon=\frac{10003011}{10000000}<2.
\]
The perturbation is nonzero: at $(t,r)=(5/2,3/2)$ it equals
$-241/75000000$. These rational checks can be reproduced by expanding the polynomial in
the Bernstein basis and applying the displayed adjoint.

\subsection{An effectively selected limit with no continuous representative}
\label{sec:everywhere-oscillating}

\begin{proposition}
\label{prop:everywhere-oscillating}
For every sample-size pair the strictly positive seed permits an
effective choice of packets in Theorem~\ref{thm:effective-L2} such that
on every nonempty open subset $O$ of the punctured domain $\Omega$,
\[
      \operatorname*{ess\,inf}_{O}P=0,
      \qquad \operatorname*{ess\,sup}_{O}P=1 .
\]
This $L^2$-computable exact p-value has no representative continuous
at any point of $\Omega$, and hence no Type-2 evaluator on $\Omega$.
The same oscillation holds for a residual set of binary limits in the
weak-star closure for the strictly positive seed.
\end{proposition}
\begin{proof}
Enumerate the rational open boxes $B_i$ with compact closure in
$\Omega\times(0,1)$, starting at $i=0$. Write $d\mu=f_1\,dt\,dr\,da$
as in Section~\ref{sec:third-constructive}. At finite stage $i$ the
numbers $\int_{B_i}u_i\,d\mu$ and $\int_{B_i}(1-u_i)\,d\mu$ are
strictly positive because $0<u_i<1$. Integration over a compact
rational box makes both computable. Search for a positive rational
$\eta_i$ less than their minimum. In selecting $v_j=u_{j+1}-u_j$,
add the finitely many strict tests
\[
       \left|\int_{B_i}v_j\,d\mu\right|
            <2^{i-j-2}\eta_i,\qquad 0\le i\le j .
\]
The packet weak-star limit is zero for each fixed state and cutoff.
Thus all these tests hold at sufficiently high frequency and the
effective frequency search terminates. All the original tests and the
$L^2$ convergence bound are retained. Since
$\sum_{j\ge i}2^{i-j-2}=1/2$, both the zero set and the one set of
the binary limit have positive measure in every $B_i$. This reasoning
also works with the compatible strict costs of the smooth positive
seed constructions.

Write the binary representative as $\mathbf1_{\{a>P(t,r)\}}$ up to a
product null set. Given a data box in $O$, take level intervals with
upper endpoint arbitrarily close to zero. Positive one mass implies
positive data measure where $P$ is below this upper endpoint.
Positive zero mass for intervals near one gives the other essential
bound. Every representative has the same essential bounds, and thus
cannot be continuous at any point. For the residual-set assertion,
in the compact state closure the two requirements
$\int_{B_i}u\,d\mu>0$ and $\int_{B_i}(1-u)\,d\mu>0$ are open and
dense, since both contain all the strict states. Intersect their
countable collection with the residual set of binary continuity points
from the proof of Theorem~\ref{thm:third-nested}.
\end{proof}

For the same family, at every fixed level $0<a<1$ the critical
threshold $g_a$ has essential infimum zero and essential supremum
infinity on every open interval of $t$ values in $J$. Indeed, apply
the essential p-value bounds in data rectangles over that interval
with $r$ arbitrarily close to zero or arbitrarily large. Where
$P(t,r)<a$ the threshold is at most $r$, and where $P(t,r)>a$ it
is at least $r$. Each rectangle supplies a set of $t$ of positive
measure. Thus none of these fixed-level thresholds has a continuous
representative on any nonempty open interval.

This obstruction concerns the selected $L^2$ equivalence class, including
all its representatives. Existence of a different exact class admitting
a pointwise evaluator throughout $\Omega$ remains a separate question.

\paragraph{Scope and open questions.}
The limit gives exact calibration. A finite evaluation bounds the
probability that its error exceeds a prescribed tolerance. A full-domain representative satisfying
Theorem~\ref{thm:third-nested} cannot be everywhere Type-2 computable.
Here is the obstruction directly. Fix $0<a<1$, put $g(t)=g(t,a)$,
$h=p+q$, and write $C_z=c z^{q+1/2}(1+z)^h$ as in
\eqref{eq:nested-density}. The exact-size identity is
\[
  \int_{r>g(t)} t^{p-1}r^{-1/2}K_z(t,r)\,dt\,dr=a/C_z .
\]
Using the two-factor continuation of the null kernel
\cite[\S\S2--3]{Linnik1964Randomized}, this identity extends to
$z\in\mathbb C\setminus(-\infty,0]$. Indeed, write
$K_z=(z+A)^{-N}(z+B)^{-N}$ with principal powers,
$A+B=1+t+r$ and $AB=t$, where $0<A<1<B$. On each compact subset
of the slit plane $|z+s|\ge c_0(1+s)$ uniformly for $s\ge0$,
so the integrable $z=1$ density supplies domination.

For $z=-1+i\epsilon$, $0<\epsilon\le1$, the denominator polynomial is
$D=-(r+\epsilon^2)+i\epsilon(t-1+r)$. Hence $|D|\ge r+\epsilon^2$
and $3|D|\ge r+\epsilon|t-1|+\epsilon^2$.
For fixed $t$ the scaled integral
$\epsilon^h\int_{g(t)}^\infty r^{-1/2}|D|^{-N}\,dr$ tends to zero
because $g(t)>0$. Integrating the second bound from $r=0$ gives the
majorant $3^N B(1/2,h)|t-1|^{-h}$ for that scaled integral away from
$t=1$; after multiplication by $t^{p-1}$ it is integrable off any
neighborhood of $1$. If $g$ had an essential positive lower bound in
such a neighborhood of radius less than one, the first bound would
give domination there too. Dominated convergence would then force
$\epsilon^h|a/C_z|\to0$, whereas its limit is $a/c>0$. Thus $g$ has
essential infimum zero in every neighborhood of $1$. Choose a rational
$r_0>0$ with $P(1,r_0)>a$. Continuity of $P(\cdot,r_0)$ at $1$ would
give $g(t)\ge r_0$ nearby, a contradiction. A Type-2 evaluator would
make this one-variable restriction continuous
\cite[Theorem~3.2]{KreitzWeihrauch}.
Practical complexity at useful tolerances remains open. In the
exactly similar nested class, attainment of the sharp expected-length
and power bounds remains open for two observations in each group.

\end{document}